\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.0in,headheight=14pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,fancyhdr,xcolor,microtype}
\usepackage{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\definecolor{navy}{RGB}{19,43,65}
\definecolor{teal}{RGB}{0,100,97}
\definecolor{grey}{RGB}{62,83,98}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Conditional rank calibration for Gaussian multiple testing},bookmarksnumbered=true,
 pdfauthor={Erdit Hoxha},pdfsubject={Gaussian multiple testing and false discovery rate}}
\allowdisplaybreaks[1]
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}

\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\indi}{\mathbf 1}
\newcommand{\Sg}{\mathcal S}
\newcommand{\Cal}{A}
\newcommand{\bhead}[1]{\par\vspace{4pt}\noindent{\bfseries\color{teal}#1}\enspace}
\newcommand{\finish}{\hfill$\square$}
\newcommand{\tlabel}[1]{\textsf{\bfseries\color{teal}#1}}
\newcommand{\thmtitle}[1]{\par\noindent\textbf{\color{teal}#1}\enspace}
\newcommand{\fdr}{\mathrm{FDR}}
\newcommand{\fdp}{\mathrm{FDP}}
\newcommand{\pow}{\mathcal P}

\newcommand{\ffoot}[1]{\par\vspace{3pt}{\footnotesize\color{grey}\raggedright #1\par}}
\newcommand{\hdr}[1]{\textsf{\bfseries\color{navy}#1}}
\begin{document}

\thispagestyle{empty}
\noindent{\color{teal}\sffamily\bfseries\small MULTIPLE TESTING\enspace $\cdot$\enspace METHODS AND THEORY\par}
\vspace{8pt}
{\raggedright\sffamily\bfseries\color{navy}\fontsize{24.5}{28.5}\selectfont
Conditional rank calibration for\\Gaussian multiple testing\par}
\vspace{7pt}
\noindent{\large Erdit Hoxha}\quad
{\small\href{https://orcid.org/0009-0002-3463-0775}{ORCID 0009-0002-3463-0775}}\par
\vspace{2pt}
\noindent{\sffamily\small\color{grey}AI-generated preprint \textperiodcentered\ Independent human review pending\par}
\vspace{4pt}
{\color{teal}\hrule height 1.1pt}
\vspace{8pt}
\noindent\hdr{Abstract}\enspace
The Benjamini--Hochberg (BH) procedure can select ranks with unusually
many false discoveries under Gaussian dependence. We give a deterministic
rule that keeps every Benjamini--Yekutieli (BY) discovery, adds only BH
discoveries and controls the false discovery rate at $q m_0/m$ for
$m_0$ true nulls among $m$ tests. The result allows every Gaussian correlation matrix, including
singular ones, and both right-sided and two-sided tests. With marginal
scores alone the rule takes $O(m\log m)$ time. We bound the best power of
any p-value rule that keeps the BY discovery event and is valid under
arbitrary dependence. With one signal at the first BH cutoff, $m=1000$
and $q=10^{-4}$, Gaussian calibration has power above $49.19\%$ uniformly
over correlations. Even randomized rules in the comparison class have
power below $41.57\%$. We also give sharp weak-signal equivalents and
conditions for recovering BH power with many signals. In a paired
twelve-design benchmark, scores-only calibration gained $8.07$ percentage
points over BY. With the true design it trailed Fithian--Lei dBH by $1.35$
points.

\section{What does Gaussianity buy?}\label{sec:intro}
A laboratory may have thousands of standardized test statistics and no
credible estimate of their joint correlation. BH~\cite{BH} uses the
largest rank $k$ whose ordered p-value passes $kq/m$. Even with Gaussian
scores, alternatives can make the passing rank coincide with an unusually
large null count~\cite{Dobriban,Meng,H86}. The worst-case false discovery
rate (FDR) can be of order $q\log(1/q)$ as $q$ decreases
\cite{Lei,Wei,H7,H7lower}. The BY correction~\cite{BY} divides every
threshold by the harmonic sum $H_m$. It works for arbitrary dependence,
but a single promising test may then need a p-value below $q/(mH_m)$.

The practical question is whether we can sometimes restore the first cutoff $q/m$
when the other observations justify it and still keep all discoveries
that survive BY. A rank-by-rank comparison of marginal probabilities
misses the effect of choosing the rank. We instead ask, for each true
null, how much it could contribute as its score moves along its entire
conditional Gaussian line. The same calculation gives an algorithm and a
sufficient event on which its power can be analyzed.

\bhead{A four-test example.}
Take $q=0.05$ and ordered p-values $0.01,0.20,0.45,0.80$. BH selects
the first label at $0.0125$. BY selects none, since its first cutoff
is $0.006$ and no later rank passes. Our scores-only rule selects the
first label under either test convention. Every other p-value exceeds
$0.1$, which suffices here by Proposition 2 and its four-label check.
No correlation information is needed to make that decision.

\vspace{8pt}
\noindent{\small\color{grey}\textbf{Keywords}\enspace
False discovery rate, multiple comparisons, Gaussian dependence, e-values.}
\newpage
\subsection{Paired comparison at a glance}\label{sec:glance}
Table~\ref{tab:head} compares the actual rejection sets on shared
realizations. The distinction between the two input groups matters.
Fithian--Lei dBH, for instance, has access to the correlations that the
scores-only procedure must allow to vary.

\begin{table}[!ht]
\centering\small\setlength{\tabcolsep}{2pt}
\caption{Power and FDR on the same data, in percent.}\label{tab:head}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
&\multicolumn{2}{c}{Panel, $q=5\%$}&\multicolumn{2}{c}{One signal}&\multicolumn{2}{c}{F20, $q=1\%$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
Method & Power & FDR & S01 & S02 & Power & FDR \\
\midrule
\multicolumn{7}{@{}l}{\itshape\color{grey}No correlation input} \\
BH & 60.01\,{\scriptsize\color{grey}(0.09)} & 3.20\,{\scriptsize\color{grey}(0.04)} & 51.23 & 50.75 & 58.23\,{\scriptsize\color{grey}(0.01)} & 1.017\,{\scriptsize\color{grey}(0.022)} \\
BY & 37.20\,{\scriptsize\color{grey}(0.08)} & 0.62\,{\scriptsize\color{grey}(0.02)} & 37.38 & 36.80 & 39.00\,{\scriptsize\color{grey}(0.01)} & 0.088\,{\scriptsize\color{grey}(0.009)} \\
Anchored BY & 38.28\,{\scriptsize\color{grey}(0.08)} & 0.66\,{\scriptsize\color{grey}(0.02)} & 37.38 & 36.80 & 39.00\,{\scriptsize\color{grey}(0.01)} & 0.088\,{\scriptsize\color{grey}(0.009)} \\
e-BH & 27.96\,{\scriptsize\color{grey}(0.08)} & 0.22\,{\scriptsize\color{grey}(0.01)} & 4.08 & 3.90 & 25.86\,{\scriptsize\color{grey}(0.01)} & 0.014\,{\scriptsize\color{grey}($<\!.001$)} \\
Singleton & 39.73\,{\scriptsize\color{grey}(0.09)} & 0.85\,{\scriptsize\color{grey}(0.03)} & 51.20 & 50.75 & 39.00\,{\scriptsize\color{grey}(0.01)} & 0.128\,{\scriptsize\color{grey}(0.016)} \\
\tlabel{Rank, scores only} & 45.26\,{\scriptsize\color{grey}(0.09)} & 1.62\,{\scriptsize\color{grey}(0.03)} & 51.23 & 50.75 & 41.20\,{\scriptsize\color{grey}(0.01)} & 0.464\,{\scriptsize\color{grey}(0.022)} \\
\midrule
\multicolumn{7}{@{}l}{\itshape\color{grey}Known signed correlation matrix or equivalent group table} \\
Fithian--Lei dBY & 53.53\,{\scriptsize\color{grey}(0.10)} & 2.20\,{\scriptsize\color{grey}(0.03)} & 51.20 & 49.83 & 48.29\,{\scriptsize\color{grey}(0.02)} & 0.594\,{\scriptsize\color{grey}(0.025)} \\
Fithian--Lei dBH & 59.88\,{\scriptsize\color{grey}(0.09)} & 3.19\,{\scriptsize\color{grey}(0.04)} & 51.23 & 50.90 & 58.37\,{\scriptsize\color{grey}(0.02)} & 0.905\,{\scriptsize\color{grey}(0.021)} \\
Lee--Ren e-BH-CC & 49.40\,{\scriptsize\color{grey}(0.10)} & 2.13\,{\scriptsize\color{grey}(0.03)} & 51.23 & 35.43 & 45.03\,{\scriptsize\color{grey}(0.04)} & 0.641\,{\scriptsize\color{grey}(0.011)} \\
\tlabel{Rank, known design} & 58.54\,{\scriptsize\color{grey}(0.10)} & 2.93\,{\scriptsize\color{grey}(0.04)} & 51.23 & 50.75 & 57.74\,{\scriptsize\color{grey}(0.01)} & 0.839\,{\scriptsize\color{grey}(0.022)} \\
\bottomrule
\end{tabular*}
\ffoot{Parentheses give one Monte Carlo standard error in percentage points.
The panel averages 12 designs with 100 tests and 8,000 draws each.
S01 and S02 show power at $q=0.01\%$ with 1,000 tests under independence
and a signed factor, respectively. F20 has 20,000 tests and 20,000 draws.
See Section~\ref{sec:study} for designs and Table~\ref{tab:rare} for
sparse uncertainties. The anchor uses fixed unboosted scores. Lee--Ren
uses one round and scale 3. BH is a benchmark with no general Gaussian FDR
guarantee.}
\end{table}

\bhead{Where the procedures differ.}
The scores-only rule gained $6.98$ percentage points over unboosted
Anchored BY on the panel, yet lost to it in three designs. With one
signal in the signed-factor example S02, it selected the signal on
$50.75\%$ of draws, compared with $36.80\%$ for BY and its anchor.
With 90 strong signals in D09, Anchored BY reached $89.98\%$ and
scores-only calibration reached $88.86\%$. The panel weights describe
these particular designs. A user who usually faces dense alternatives
may reasonably give them different weights.

\bhead{Relation to existing methods.}
Fithian and Lei~\cite{FL} condition on Gaussian residuals to calibrate
a threshold for each label. Lee and Ren~\cite{LR} use conditional
calibration to boost e-BH~\cite{WR}. Ramdas~\cite{Ramdas} uses
intersection tests to enlarge an anchor set. Ghosh and Sarkar~\cite{GS}
study dependence-aware two-sided Gaussian testing. Our procedure
recomputes a pilot rank with the tested p-value set to zero, integrates
the larger of the BY contribution and the proposed extra contribution,
then checks that the final number of discoveries supports every offer.
A uniform bound on changes of evidence makes this calculation possible
even without observing the correlation matrix.

Section~\ref{sec:rule} proves validity. Section~\ref{sec:one} compares
Gaussian and arbitrary-dependence rules, including randomized rules.
Section~\ref{sec:many} studies recovery of BH power.
Section~\ref{sec:study} and Appendices~\ref{sec:competitors}
and~\ref{sec:full} report the benchmark, paired differences and
implementation checks.
\clearpage

\section{Conditional rank calibration}\label{sec:rule}

Let \(m\ge1\) and \(Z\sim N_m(\mu,\Sigma)\) with unit diagonal, any positive semidefinite correlation matrix, and arbitrary fixed means. Write \(\Phi,\phi\) for the standard normal cdf and density and put \(Q=1-\Phi\). Choose one convention and a level \(0<q<1\) in advance.

\begin{itemize}
\tightlist
\item
  Right tests use \(X_i=Z_i\), \(p_i=Q(X_i)\) and true nulls \(\mu_i\le0\).
\item
  Two-sided tests use \(X_i=|Z_i|\), \(p_i=2Q(X_i)\) and true nulls \(\mu_i=0\).
\end{itemize}

Let \(\mathcal H_0\) be the true null set. Put \(m_0=|\mathcal H_0|\), \(\beta=q/m\), \(u_i=p_i/\beta\) and \(H=H_m=\sum_{j=1}^m1/j\). Use \(R_a\) for the largest integer \(k\in[1,m]\) with \(\#\{j:u_j\le ak\}\ge k\), or 0. The step-up set \(A_a\) consists of the observations with \(u_i\le aR_a\) when \(R_a>0\). Put \(B=R_{1/H}\). The two reference procedures are BY~\cite{BY} at \(q\), with set \(A_{1/H}\), and BH~\cite{BH} at \(q\), with set \(A_1\).

\thmtitle{Theorem 1 (finite-sample FDR control).} For every finite model above, the deterministic rule below satisfies \[
       A_{1/H}\subseteq A\subseteq A_1\ \text{pointwise},\qquad
       \mathrm{FDR}(A)=\mathbb E\frac{|A\cap\mathcal H_0|}{|A|\vee1}\le\frac{m_0}m q.
\] This holds for the version using only marginal scores and for the version given the true correlation matrix. An externally valid deterministic bound on absolute pairwise correlations can replace the bound 1 in the first version. The result requires a valid bound or the actual correlations when this extra information is used. Estimating correlations from the same scores and treating the estimates as exact is outside the guarantee.

\subsection{Which discoveries to keep}

Fix \(\gamma\in[1/H,1]\). Write \(K_{a,i}\) for \(R_a\) after forcing \(p_i\) to zero. Put \(D_i=K_{\gamma,i}\). These ranks are positive. A forced rank is a recomputation of the step-up rule with all \emph{other} scores held at their observed values.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Give each BY discovery required rank \(B\). All others initially have required rank \(m+1\).
\item
  For a candidate \(i\in A_1\setminus A_{1/H}\) with \(u_i\le D_i\), perform the cost check in Section~\ref{sec:bins}. On passing, assign it required rank \(D_i\).
\item
  Take the largest \(k\) with at least \(k\) required ranks at most \(k\). Reject all labels with required rank at most this value, or select none if no rank qualifies. A prefix version takes the largest \(k\) for which the \(k\) smallest marginal p-values all have required rank at most \(k\), breaking ties by the input order. It selects these \(k\).
\end{enumerate}

Both choices preserve BY. If \(k\) is selected then each discovery has \(u_i\le k\), so \(R_1\ge k\) and all discoveries belong to \(A_1\). The last check is essential. Returning every passing candidate separately can invalidate the proof. The default version is e-BH~\cite{WR} with e-values equal to the reciprocal of \(\beta\) times the reciprocal required rank, using zero for no offer.

The software fixes \(\gamma=\max\{1/H,1-c_\gamma H^{-1/4}\}\) by default. It uses \(c_\gamma=0.30\) with known correlations and \(c_\gamma=0.30+0.60\lambda\) with a predeclared absolute bound \(\lambda\) (default 1). This tuning affects power. Theorem 1 holds for any fixed legal choice. Selecting the most favorable pilot after seeing the discoveries is outside the proof.

\subsection{Charging each possible rank on a Gaussian line}\label{sec:cost}

On a true-null line for \(i\), hold the Gaussian residuals \(Y_j=Z_j-\Sigma_{ji}Z_i\), \(j\ne i\), fixed. They are independent of \(Z_i\) by joint normality and zero covariance, including when \(\Sigma\) is singular. For two-sided testing also hold the sign \(s\) of \(Z_i\) fixed. For right tests put \(s=1\) without conditioning on any sign. Let \(b=1\) or 2 be the tail multiplier and \(x(v)=Q^{-1}(\beta v/b)\). Along this line the other coordinates are \[
             Z_j(v)=Y_j+s\Sigma_{ji}x(v), \qquad 0<v\le m.
\] For a BH candidate, substituting \(v=u_i\) recovers the observations. Write \(K_a(v)\) for the forced rank on that line at multiplier \(a\), and \(D(v)=K_\gamma(v)\). These are well defined at all points except immaterial endpoints. The forced coordinate still has p-value zero in the rank calculation.

The exact mandatory price and the cumulative cost are \[
 b_0(v)=\frac{\mathbf1\{Hv\le K_{1/H}(v)\}}{K_{1/H}(v)},\qquad
 C(u)=\int_0^m w(v)\max\left\{b_0(v),\frac{\mathbf1\{v\le u\}}{D(v)}\right\}\,dv .
\] Here \(w=1\) for two-sided testing. For right tests set \(w(v)=\exp((\min\{x(v),0\})^2/2)\), equal to one throughout if \(q\le 1/2\). The forced rank \(K_a(v)\) is the actual rank with \(i\) rejected precisely if \(v\le a K_a(v)\). Indeed forcing cannot decrease the rank. Conversely if \(i\) passes the forced cutoff that rank passes before forcing. If \(i\) already belonged to the original rejection set, it counted at every larger rank as well. Thus \(b_0\) is exactly the BY individual contribution, including ties.

\textbf{Cost principle.} Any test that supplies an upper bound \(\widehat C_i\ge C(u_i)\) and only admits extra offers if \(\widehat C_i\le1\) is valid. The bound may depend on the observation. The ideal function \(C\) on a fixed line must refer to the same pilot and true slopes throughout that line. It is continuous and nondecreasing in \(u\), regardless of the number or direction of the jumps of \(D\).

\bhead{Proof of Theorem 1.} For a boundary null the conditional density of \(u_i\) is \(\beta\) on \([0,1/\beta]\). For a right composite null the density relative to this uniform law at \(v\) is \(\exp(\mu_i x(v)-\mu_i^2/2)\le w(v)\), by maximizing over \(\mu_i\le0\). If \(C(0)\le1\), set \(u_*=\max\{u\in[0,m]: C(u)\le1\}\). Write \(J_i\) for the reciprocal required rank on an offer and zero when the rank is \(m+1\). Then \(J_i\) is bounded throughout the line by \(\max(b_0(v),\mathbf1\{v\le u_*\}/D(v))\) and is zero outside \([0,m]\). Hence \(\mathbb E[J_i\mid Y,s]\le\beta C(u_*)\le\beta\). The maximum in the integral prevents charging a BY contribution twice.

If \(C(0)>1\) there are no extra offers anywhere on that line. The BY price alone is bounded by the decreasing function \(\mathbf1\{0<v\le m/H\}/\lceil Hv\rceil\), whose integral is \(\sum_{j=1}^m1/(Hj)=1\). Conditional right-null p-values are superuniform, so this gives the same conditional bound. The same reasoning works at equality. Finally every rejected \(i\) has \(1/|A|\le J_i\). Summing \(\mathbb E J_i\le\beta\) over true nulls proves the FDR claim.\finish

This proof does not require the chosen rank to be monotone in a null score. In particular, the alternatives can create arbitrarily many separated rank crossings. The disjoint contributions to the same null's cost are all charged before the offer is made.

\subsection{Bounds that hold between grid points}\label{sec:bins}

Use cells \((a,d]\) partitioning \((0,m]\). Bound each closed cell by three integers \[
    L\le K_{1/H}(v)\le U,\qquad M\le K_\gamma(v),\qquad
    1\le L\le M\le m,
\] valid for every \(v\) there. Set \(w_d=1\) in the two-sided case and \(w_d=w(d)\) otherwise. Use the sum over cells of \[
 w_d\int_a^d \max\left\{
    \frac{\mathbf1\{Hv\le U\}}{\max(L,\lceil Hv\rceil)},
    \frac{\mathbf1\{v\le u_i\}}M\right\}\,dv .
\] The sum bounds the continuous integral from above, even if ranks jump several times within one cell. The integral uses the whole cell. Since \(w\) is nondecreasing, every integrand is bounded in the required direction.

For the first term put \(r=\min(Ht,U)\) and \(j=\lfloor r\rfloor\). With \(H_0=0\), its primitive from 0 to \(t\) is \[
 P_{L,U}(t)=\frac1H
 \begin{cases}
 r/L,& r\le L,\\
 1+H_j-H_L+(r-j)/(j+1),& r>L .
 \end{cases}
\] This follows by splitting at integer values of \(Hv\). Put \(e=\min(d,\max(a,u_i))\) and \(f=\min(e,\max(a,\min(M,U)/H))\). The cell charge divided by \(w_d\) is \[
              P_{L,U}(f)-P_{L,U}(a)+(e-f)/M+P_{L,U}(d)-P_{L,U}(e).
\] Indeed, on the active prefix the second term only needs to replace the first after \(Hv=\min(M,U)\). Any overlap at equal values is immaterial.

\textbf{Known correlation.} Each other score ranges over an interval with endpoints \(Z_j+s\Sigma_{ji}(x(a)-X_i)\) and \(Z_j+s\Sigma_{ji}(x(d)-X_i)\). At \(a=0\) use the appropriate infinite endpoint, keeping a zero-slope score unchanged. For two-sided evidence the minimum absolute value is zero when that interval crosses zero. Otherwise use the smaller absolute endpoint. The maximum is the larger absolute endpoint. For right testing take the ordinary minimum and maximum. Force the tested p-value to zero. Compute the two lower ranks on the vector of minimum evidences, and the upper BY rank on the vector of maxima. Monotonicity in evidence proves the required bounds. No matrix inverse or conditional variance division is used.

\textbf{Unknown or bounded correlations.} In the absence of additional information take \(\lambda=1\). If the pivotal \(u_i\) lies in a cell \([a',d']\), bound every evidence change by \[
             \Delta=\lambda\max\{x(a')-x(d),x(a)-x(d')\}.
\] The triangle inequality for absolute values proves this for both tails. With \(X_{[1]}\ge\cdots\ge X_{[m]}\) the observed evidence order, take \(L\) to be the maximum of 1 and the ranks \(k\) passing \(X_{[k]}-\Delta\ge x(k/H)\). For \(M\) change the right side to \(x(\gamma k)\). For \(U\) include 1 and the ranks \(k\ge2\) passing \(X_{[k-1]}+\Delta\ge x(k/H)\). Forcing one observation can supply one hit but cannot remove any. These simultaneous bounds work for every compatible covariance. All non-BY offers have \(u_i>1/H\), so the pivot cell need not have an infinite endpoint. An integration cell starting at zero can always use \((L,U,M)=(1,m,1)\).

\textbf{Computational cost.} Sort once. For a label occupying sorted position \(r\), the forced rank equals the maximum of \(R_\gamma\) and the passing ranks \(k\le r\) using \(u_{(k-1)}\) in place of \(u_{(k)}\), with \(u_{(0)}=0\). For \(k>r\) the order statistic does not move. One prefix maximum therefore supplies all forced ranks. Required ranks for the final selection are integers and can be counted by a histogram. With \(G\) cells the unknown-correlation implementation forms three suffix maxima of the observed margins, so a binary search for the last passing rank costs \(O(\log m)\). All pairs of pivot and integration cells require \(O(G^2\log m)\) time. Within the pivot cell only the integral endpoint \(u_i\) varies and its charge takes constant time per row. The total is \(O(m\log m+G^2\log m)\) time and \(O(m+G^2)\) storage. With \(G=O(\log m)\) this is \(O(m\log m)\) time and \(O(m)\) space. A known-correlation row takes \(O(Gm)\) using first-passing-rank histograms. Only nominated rows need this work. Reading and checking a supplied dense matrix separately costs \(O(m^2)\), with an optional \(O(m^3)\) eigenvalue diagnostic.

The default first interval ends at \(v_{\min}=1/(10H)\), with \(G-1\) geometric intervals from \(v_{\min}\) to \(m\). The ratio is at most 2 in known mode and \(9/8\) in bounded mode. The implementation uses at least 16 intervals. All stated complexity estimates count scalar special-function evaluations as constant-time operations.

\textbf{Shortcuts.} The rule returns BH for known independence or for right tests with known nonnegative correlations. For each true null its forced BH rank on the line is nonincreasing in \(v\) (constant under independence). Eligibility \(v\le K_1(v)\) is an initial interval with endpoint \(t\). At all earlier values \(K_1(v)\ge t\) by monotonicity. Its reciprocal integrates against the conditional law to at most \(\beta\), by superuniformity. This proves the shortcut, including nonpositive null means. The same argument applies to a single test. Appendix~\ref{sec:group} gives a low-memory implementation when correlations are known by group.

\bhead{Why the cost check matters.}
For two right-sided zero-mean tests with \(-1<\rho<0\) and \(q<1/2\), the excess of ordinary BH over \(q\) is the probability of both p-values in \((q/2,q]\) minus the probability of both in \((0,q/2]\). This follows by inclusion and exclusion and the two uniform margins. The joint p-value density increases strictly in each argument in this square. Indeed at positive scores \(x,y\), the derivative with respect to \(x\) of the log ratio of joint to product density is \((\rho y-\rho^2 x)/(1-\rho^2)<0\), and the p-value is decreasing in the score. The square adjacent to zero therefore has smaller probability. With \(\gamma=1\), using every BH candidate without the cost check would reproduce this invalid rule.

\section{The power available from Gaussianity alone}\label{sec:one}
The scores-only implementation uses no matrix, yet can exploit a
distributional restriction that an arbitrary-dependence procedure cannot
assume. We first isolate a case in which this difference is measurable.
Throughout this section $m\ge4$ and $0<q\le1/2$. Put $c=\beta/H$ and
$z(t)=Q^{-1}(t/b)$, so that $x(v)=z(\beta v)$.

\bhead{Comparison class.}
A measurable competitor uses the p-values and possibly external randomization.
It must make a discovery with probability one whenever BY makes any.
For \emph{every} joint law with uniform margins under the global null it
must have probability at most $q$ of any discovery. We do not require
permutation symmetry, monotonicity or even control under partial nulls.
The upper bounds therefore also apply if the competitor must keep
each BY discovery and control the false discovery rate (FDR) under arbitrary dependence.

The two requirements are imposed for the same $m$ and $q$ at which power
is evaluated. The competitor receives no side information about the joint
law. The restriction to a p-value rule includes our scores-only rule as a
type of input, but that rule guarantees validity only for jointly Gaussian
scores. A dependence-specific procedure such as dBH supplied with the true
matrix is outside this comparison.

\subsection{A bound on the rejection probability}
Let $I_k=((k-1)c,kc]$ for $1\le k\le m$ and $I_\infty=(mc,1]$.
Endpoints at zero have zero probability in the applications. Set
$g(t)=1/k$ on $I_k$ and $g(t)=0$ on $I_\infty$, with $g(0)=1$.
Define $a(p)$ as the probability of at least one rejection given $p$,
averaging any internal randomization.

\bhead{Lemma 1.}
For every competitor and every probability law $\nu$ with absolutely
continuous one-dimensional margins $\nu_i$,
\[
 \int a(p)\dd\nu(p)
 \ \le\
 \sum_{i=1}^m\sum_{k=1}^{m-1}\frac{\nu_i(I_k)}{k}
  +\max_{1\le i\le m}\nu_i(I_m). \tag{3.1}
\]
The joint law may be singular. No assumption of uniform margins under $\nu$
is required. Conversely, for rules satisfying the BY requirement,
(3.1) for all such $\nu$ implies the required global-null bound by taking
uniform margins.

\bhead{Proof.}
First let the marginal densities of $\nu$ be bounded. Start a null law
with a component of mass $\varepsilon$ drawn from $\nu$.
Write $\lambda$ for Lebesgue measure on $(0,1]$. For small $\varepsilon>0$,
the remaining marginal measures $\lambda-\varepsilon\nu_i$ are positive.
Their masses on $I_k$ are $d_{ik}=c-\varepsilon\nu_i(I_k)$.

For $k<m$ allocate a separate component of mass
$w_k=\sum_i d_{ik}/k$. Choose exactly $k$ labels with inclusion probabilities
$d_{ik}/w_k$. These probabilities sum to $k$ and are in $[0,1]$ for
small $\varepsilon$, since $w_k\to mc/k>c$. Such a choice is possible.
Every vector in the unit cube summing to an integer $k$ is a mixture of
zero-one vectors of sum $k$. Indeed, move any pair of fractional entries
in opposite directions until one hits a boundary, and express the original
as a convex combination of the two endpoints. Iterate.

For $k=m$ allocate mass $w_m=\min_i d_{im}$ and choose all labels.
The mass remaining after these components and the initial component is
nonnegative for small $\varepsilon$, since $\sum_k w_k\to mcH=q<1$.
On each component $k$, draw each chosen coordinate from its remaining
marginal measure on $I_k$, normalized to mass one. This uses exactly
$d_{ik}$ on each earlier interval and $w_m$ on the last. Fill all unassigned
slots of coordinate $i$ outside the initial component from its normalized
unused measure, supported on $I_m\cup I_\infty$. This is possible since
its unused mass equals the probability of these slots.

Every margin is now uniform. Component $k$ always triggers BY, regardless
of the fill. The global-null probability of rejection is therefore at least
\[
 \varepsilon\int a\dd\nu+\sum_{k=1}^m w_k
 =q+\varepsilon\left(\int a\dd\nu-
 \sum_{i=1}^m\sum_{k<m}\frac{\nu_i(I_k)}k-\max_i\nu_i(I_m)\right).
\]
This proves (3.1). For unbounded densities $f_i$ condition $\nu$ on
$\max_i f_i(p_i)\le L$. These events increase to probability one,
and the conditional marginal densities are bounded. Passing to the limit
in the finite list of bounded expectations proves the assertion.\finish

The reciprocal weights $g$ are those of the grid harmonic construction
of Vovk, Wang and Wang~\cite{vww}. Lemma 1 uses a distributional
inequality at a single level, including for nonsymmetric randomized
decisions. The maximum in (3.1) accommodates unequal marginal masses in
the last interval.

\subsection{The best power with one signal}
Let label 1 be the sole signal, with magnitude $\theta>0$, and $n=m-1$.
Null means are zero for the power comparisons. With $F$ the signal p-value
distribution function, put
\[
 \begin{aligned}
 F(t)&=Q(z(t)-\theta)+(b-1)Q(z(t)+\theta),\qquad F(0)=0,\\
 d_k&=F(kc)-F((k-1)c),\qquad
 M=n(\beta-c/m)+\max\{d_m,c\}.
 \end{aligned}
\]
Write $W_R,W_D$ for the supremum of signal power in the randomized and
deterministic comparison classes, respectively.

\bhead{Proposition 1.}
Uniformly over Gaussian correlations, including singular ones,
\[
 \sum_{k=1}^m d_k/k\ \le W_R\le\sum_{k<m} d_k/k + M ,
 \qquad d_1\le W_D\le d_1+2M . \tag{3.2}
\]
Both lower bounds hold even if the competitors must retain every BY
discovery and control FDR at $qm_0/m$ for arbitrary dependence of
superuniform null p-values, with $m_0$ true nulls.

\bhead{Upper bounds.}
The randomized bound follows by applying (3.1) to the Gaussian p-value
law. All margins have densities, including when the correlation matrix
is singular. The chance of selecting the signal cannot exceed the chance
of any rejection.

For a deterministic procedure let $\mathcal E$ be the event of a discovery with
$p_1>c$. If it has positive probability, condition the p-value law on $\mathcal E$
and multiply (3.1) by $\PP(\mathcal E)$. The left side equals $\PP(\mathcal E)$ since the
decision is deterministic. The signal's first $m-1$ intervals contribute at
most $\PP(\mathcal E)/2$. The other terms together cost at most $M$, by dropping
the restriction to $\mathcal E$ in each of them. Hence $\PP(\mathcal E)\le2M$.
Including $p_1\le c$ proves the second upper bound.

\bhead{Lower bounds.}
BY itself always selects label 1 if $p_1\le c$. For a randomized
competitor, draw one independent $U\sim\mathrm{Unif}(0,1)$ and return
\[
          \mathrm{BY}\ \cup\ \{i:U\le g(p_i)\}.
\]
This simple use of the grid harmonic weights and a common random
variable is related to the randomized procedures in \cite{xr}.
For each fixed input the expected contribution of label $i$ to the
false discovery proportion if null is at most $g(p_i)$. Indeed if BY
selects $R>0$ labels including $i$, then $p_i\le Rc$ implies
$g(p_i)\ge1/R$ and the final set has at least $R$ members. Otherwise
$i$ is added with probability $g(p_i)$ and contributes at most one.
A superuniform null gives $\E g(p_i)\le cH=\beta$ by monotonicity,
so summation proves FDR control. The chance of selecting label 1
is at least $\E g(p_1)=\sum_{k=1}^m d_k/k$.\finish

\bhead{Why retaining BY matters.}
Bonferroni alone controls FDR under arbitrary dependence and has
single-signal power $F(\beta)$. It is outside the comparison class.
For example, if every p-value equals $q/H$, BY selects all labels
and Bonferroni selects none. The Gaussian gain proved here concerns
the ability to recover singleton power \emph{while keeping} the
discoveries that BY already makes.

\subsection{How to recover a single discovery}\label{sec:single}
The following simple rule supplies a sufficient event for the full
procedure. No correlations are supplied to either rule here. The multiplier
$\omega=9/8$ matches the grid of Section~\ref{sec:bins}. Set $n=m-1$ and
\[
 \begin{aligned}
 h_k&=z(kc)+z(\omega kc)-z(c/\omega),&&3\le k\le m,\\
 s_j&=\max\{(j+1)\beta,\ \min(1,bQ(h_{j+2}))\},&&1\le j<n,\\
 s_n&=q,\qquad t_j=\max_{\ell\le j}s_\ell,&&1\le j\le n.
 \end{aligned}\tag{3.3}
\]
All quantiles exist since $\omega mc=\omega q/H<1$. Start with BY. Only if BY is
empty, reject the label with smallest p-value when
\[
       p_{(1)}\le\beta,\qquad p_{(j+1)}>t_j\quad(1\le j\le n). \tag{3.4}
\]
Call this procedure $\Sg$. Condition (3.4) ensures a unique smallest value
and precludes every BH crossing at a rank larger than one. Thus
$\mathrm{BY}\subseteq\Sg\subseteq\mathrm{BH}$ pointwise.
This costs $O(m\log m)$ time and $O(m)$ space, counting normal quantiles as constant-time operations.

\bhead{Proposition 2.}
For either test convention and every mean configuration,
\[
               A_{1/H}\subseteq \Sg\subseteq A\subseteq A_1,
        \qquad \fdr(\Sg)\le m_0\beta ,\tag{3.5}
\]
where $A$ uses the scores-only grid. We prove the FDR bound separately
because inclusion in a valid set alone does not imply FDR control.

\bhead{Proof.}
Fix a true null $i$ and use the conditional Gaussian line of
Section~\ref{sec:cost}, writing $v$ here for the p-value in its original
units. Conditionally it is uniform in the folded case and superuniform
in the right case. The other raw scores are $Y_j+s\Sigma_{ji} z(v)$.
If $i$ is never added by (3.4) on this line, its conditional expected
contribution is at most $\E[g(v)\mid Y,s]\le\beta$ as for BY.
Otherwise take any witness $u\in(c,\beta]$ at which $i$ is added.
We claim that BY cannot select $i$ anywhere on the line at $v>\beta$.
A crossing there selecting $i$ at rank $k$ would have $v\le kc$, so
$k\ge3$ since $H>2$. At least $k-1$ other scores would have evidence
at least $z(kc)$. From $u$ to $v$ the absolute change of each evidence
is at most $z(c)-z(kc)$, since $|\Sigma_{ji}|\le1$ and taking absolute
values cannot increase a distance. At $u$ those $k-1$ evidences would
therefore be at least
\[
                     2z(kc)-z(c)\ \ge\ h_k.
\]
This contradicts (3.4) with $j=k-2$, which permits at most $k-3$ other
p-values at or below $\min(1,bQ(h_k))$.

Thus in this second case every selection of $i$ is supported on
$v\le\beta$, so its conditional expected contribution is again at most
$\beta$. Integrate the line bounds and sum over true nulls.

For set inclusion suppose (3.4) adds $i$. Both the observed BH rank
and the forced pilot rank are one, since no larger rank could pass
even after forcing that label. The cost integrand in
Section~\ref{sec:bins} is at most one on $[0,1]$ in its scaled units.
Suppose there is $v>1$ in an integration cell with $Hv\le U$, and
write $k=U\ge3$. Both cells have lower endpoints at least
$1/(\omega H)$ since $u_i>1/H$ and $v>u_i$. Their upper endpoints
are at most $\omega k/H$. Hence
$\Delta\le z(c/\omega)-z(\omega kc)$ and the test for $U$ gives
$X_{[k-1]}\ge h_k$. This contradicts (3.4) at $j=k-2$. The cost
bound is at most one, and the required rank of one is met for either
final selection. This proves the inclusion.\finish

\bhead{Why Gaussianity matters.}
For a negative control take $m=4$, $q=1/20$, $c=3/500$.
For $k=1,3,4$ use mass $4c/k$ to draw a uniform $k$-subset with
p-values uniform on $I_k$. Instead of a pair in $I_2$, use mass
$4c$ to draw a single uniform label with p-value uniform on $I_2$
and its three companions uniform on $(1/10,1]$. Each margin now
uses density one on $(0,4c]$ and $3c/(9/10)$ on $(1/10,1]$.
Fill all unassigned slots, including the remaining component, from
the normalized unused uniform margin. Thus each margin is uniform.
The verifier gives $t_j<1/10$ for both tails and $2c<\beta$.
Exactly the designated components reject, giving global-null FDR
$q+2c=0.062$ outside the Gaussian model.

\subsection{Finite power bounds}
At the one-signal law let $N(t)$ count null p-values at most $t$.
If $p_1\le\beta$ and $N(t_j)<j$ for all $j$, the signal is selected by
$\Sg$. Hence power is at least $F(\beta)-E$, where
$E=\PP\{\exists j\le n:N(t_j)\ge j\}$.
Under arbitrary dependence
\[
 E\le n\sum_{j=1}^n \frac{t_j-t_{j-1}}j,\qquad t_0=0. \tag{3.6}
\]
Indeed give each null with p-value in $(t_{j-1},t_j]$ weight $1/j$.
A crossing requires total weight at least one. Take expectations.

If there are $J$ classes of $N=n/J$ nulls, independent within each,
a crossing in $((r-1)J,rJ]$ requires at least $r$ hits in one class
at threshold $t_{rJ}$. A union bound gives
\[
                      E\le J\sum_{r=1}^{N}\binom Nr t_{rJ}^{\,r}. \tag{3.7}
\]
For complete independence the bound for power improves to
$F(\beta)-(F(\beta)-F(c))E$, since $p_1\le c$ always suffices.
At $\theta=z(\beta)$ use $F(\beta)\ge1/2$ and (3.7) with $J=1,3$
for the first two rows of Table~\ref{tab:cert}, respectively, then (3.6) for both
remaining rows. The upper bounds use (3.2).

\begin{table}[htbp]
\centering\small
\caption{Strict analytic power bounds with 1,000 tests and one signal.}
\label{tab:cert}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
& & \multicolumn{1}{c}{Lower bound} &\multicolumn{2}{c}{Upper bounds}\\
\cmidrule(l){4-5}
$q$ & Design & $\Sg$ and $A$ & $W_R$ & $W_D$\\
\midrule
$0.05$   & Independent & 47.98\% & 44.44\% & 42.71\%\\
$0.01$   & Three classes & 45.86\% & 41.14\% & 35.84\%\\
$0.001$  & Unrestricted & 43.63\% & 41.03\% & 35.33\%\\
$0.0001$ & Unrestricted & 49.19\% & 41.57\% & 36.18\%\\
\bottomrule
\end{tabular*}
\ffoot{Power is the probability of selecting the signal. Its magnitude $z(\beta)$
depends on the level and the choice of tail. Both choices satisfy the listed
bounds. The second row splits the 999 null scores into three classes
of 333 independent scores each. Cross-class and signal correlations can be
arbitrary subject to positive semidefiniteness. Neither Gaussian rule is
given this structure. $W_R,W_D$ refer only to the comparison class of
Section~\ref{sec:one}. These claims are checked by interval arithmetic.}
\end{table}

\subsection{The loss from requiring arbitrary-dependence validity}
Let $q\downarrow0$, $m\to\infty$ and $m\le q^{-a_0}$ for fixed $0<a_0<2$.
Keep the one-signal setting above. Put $x=z(\beta)$ and
write $P_G$ for the power of either $\Sg$ or $\Cal$.
All conclusions below are uniform over the Gaussian correlation matrix.
They hold for both tail conventions.

\bhead{Theorem 2 (one signal).}
For a signal at the first BH threshold plus a fixed offset,
$\theta=x+d$ with $d\in\mathbb R$, either $W=W_D$ or $W=W_R$ satisfies
\[
      P_G-W=\frac{\phi(d)\log H}{x}+O(1/x). \tag{3.8}
\]
For a weaker signal $\theta=r x$, where $0<r<1$ is fixed and
$(1-r)^2(1+a_0)<(2-a_0)/3$, define
\[
       C_r=\sum_{k=1}^{\infty}\frac{k^{1-r}-(k-1)^{1-r}}k .
\]
Then
\[
 \frac{P_G}{W_D}\sim H^{1-r},\qquad
 \frac{P_G}{W_R}\sim\frac{H^{1-r}}{C_r}. \tag{3.9}
\]
The same statements hold if the comparison classes additionally require
full FDR control under arbitrary dependence and pointwise preservation
of all BY discoveries. For instance $a_0=1$, $r=2/3$ give order $H^{1/3}$.
Both powers in each ratio in (3.9) tend to zero.

\bhead{Proof. Bounding null crossings.}
Let $L_q=\log(1/q)$. The inequalities
$\phi(y)y/(1+y^2)\le Q(y)\le\phi(y)/y$ for $y>0$ follow by a single
integration by parts. They imply
$z(t)=\sqrt{2\log(1/t)}+O(\log\log(1/t)/\sqrt{\log(1/t)})$
as $t\downarrow0$. For $3\le k\le m$ put $a=\log(m/k)/L_q\in[0,a_0]$.
Since $H=O(L_q)$, (3.3) gives uniformly
\[
  \frac{h_k}{\sqrt{2L_q}}
    \ge 2\sqrt{1+a}-\sqrt{1+a_0}-o(1).
\]
The main term on the right is positive, and
\[
 (2\sqrt{1+a}-\sqrt{1+a_0})^2-a
   =3\left(\sqrt{1+a}-\tfrac23\sqrt{1+a_0}\right)^2+\tfrac{2-a_0}{3}.
\]
For any $0<\eta<(2-a_0)/3$ the normal tail bound thus gives
$bQ(h_k)\le 2(k/m)q^\eta$ for sufficiently small $q$. The other
threshold in (3.3) is no larger than a constant times $(j/m)q^\eta$
as well, and running maxima preserve this estimate.
Substituting $t_j=O((j/m)q^\eta)$ in (3.6), after summation by parts,
gives $E=O(Hq^\eta)$.

If a signal with $p_1>\beta$ is selected by BH, a rank $j+1\ge2$
has at least $j$ nulls with $p_i\le(j+1)\beta\le t_j$.
The two inclusions and the finite lower bound above therefore yield
\[
                  |P_G-F(\beta)|\le E=O(Hq^\eta). \tag{3.10}
\]

\bhead{Signals at the threshold.}
For $t\in[c,mc]$, $z(t)$ is bounded below by a fixed positive multiple
of $x$ for small $q$. The absolute derivative of $z(t)$ in $\log t$ is
$Q(z(t))/\phi(z(t))\le1/z(t)$. Since Gaussian densities are bounded,
$d_k=O(\log(k/(k-1))/x)$ for $k\ge2$. Thus (3.2) gives
$W=F(c)+O(1/x)$ for both classes, using the summability of
$\log(k/(k-1))/k$ and $q=o(1/x)$.

The same derivative and the tail inequalities give
\[
 z(c)=x+\frac{\log H}{x}
       +O\left(\frac{(1+\log H)^2}{x^3}\right).
\]
Indeed, on $[c,\beta]$ the absolute derivative equals
$1/x+O((1+\log H)/x^3)$ by the derivative bound and the two tail
inequalities. With $\theta=x+d$, the reverse tail for a folded test
is $o(1/x)$. Taylor expansion, $(\log H)^2=o(x)$ and (3.10)
give (3.8).

\bhead{Signals below the threshold.}
Put $\theta=r x$ and choose
$(1-r)^2(1+a_0)<\eta<(2-a_0)/3$. The lower normal tail bound shows
$F(\beta)\ge q^{(1-r)^2(1+a_0)+o(1)}$.
For every fixed integer $k\ge1$,
\[
       \frac{F(c)}{F(\beta)}\sim H^{-(1-r)},\qquad
       \frac{F(kc)}{F(c)}\longrightarrow k^{1-r}. \tag{3.11}
\]
To verify the first equivalence, the forward Gaussian cutoff increases
from $(1-r)x$ by $\log H/x+O((1+\log H)^2/x^3)$.
The change in half its square is $(1-r)\log H+o(1)$.
The prefactors in the tail inequalities have ratio tending to one.
For the second equivalence use the increment $-\log k/x+o(1/x)$.
The reverse tail divided by the forward tail tends to zero in both
calculations since $r>0$. In particular $Hq^\eta=o(F(c))$.

To justify summing (3.11), let $f=F'$. Its expression is
$e^{-\theta^2/2}$ times $e^{\theta z(t)}$ on the right or
$\cosh(\theta z(t))$ for folded tests. It is decreasing.
On $[c,mc]$ the absolute derivative of $z(t)$ in $\log t$ is
at least $z(c)/(1+z(c)^2)$ eventually, since $z(mc)\to\infty$.
It follows that $f(t)\le2 f(c)(t/c)^{-r/2}$ for all sufficiently
small $q$. As $cf(c)\le F(c)$, one has
$d_k/F(c)\le2(k-1)^{-r/2}$ for $2\le k\le m$.
Thus $d_m=o(F(c))$ and dominated convergence gives
\[
           \sum_{k=1}^m\frac{d_k}{k F(c)}\longrightarrow C_r.
\]
Now $M=o(F(c))$. The matching bounds (3.2) yield $W_D\sim F(c)$ and
$W_R\sim C_r F(c)$. Using (3.10) and (3.11) proves (3.9).\finish

\subsection{Several weak signals and two ways to limit extra rejections}\label{sec:several}
The distinction between a discovery and a correct identification matters with
more than one signal. Let $S$ be the set of $s$ signals and measure power by
$\pow(D)=\E|D\cap S|/s$ for a decision set $D$. Extend $W_D,W_R$ to
this objective. Write $W^{\rm in}$ for the corresponding supremum when
the output must also be contained in BH pointwise. Write $W^{\rm prop}$
when instead FDR must be at most $m_0\beta$ for \emph{every} configuration of
superuniform nulls and arbitrary other p-values under arbitrary dependence.
The latter is stronger than requiring FDR at most $q$.

\bhead{Corollary 1 (several weak signals).}
Keep the weak-signal conditions of Theorem 2, with $1\le s\le H^K$ for
fixed $K>0$. All signals have magnitude $rx$ and are positive for right
tests. Assume $|\Sigma_{ij}|\le\rho_*<1$ for distinct $i,j\in S$, with
no further restriction on null rows. Uniformly over these designs,
\[
 \begin{array}{ll}
 \pow(\Sg)\sim\pow(A)\sim F(\beta),&
 W_D\sim sF(c),\qquad W_R\sim s C_r F(c),\\[2pt]
 W_D^{\rm in}\sim W_D^{\rm prop}\sim F(c),&
 W_R^{\rm in}\sim W_R^{\rm prop}\sim C_r F(c).
 \end{array}
\]
Here $A$ again uses scores only. Both restricted equivalents continue to hold
when both restrictions are imposed together and every BY label must be kept.
Thus (3.9) extends to either restricted class. In the broad class its ratios
are divided by $s$ and diverge if $s=o(H^{1-r})$.

\bhead{Proof. Rare simultaneous hits.}
Choose $\eta$ as in the weak-signal proof. Let $T=cH^L$ with $L>1$ a
sufficiently large fixed number. Eventually $T<mc$. For every fixed $D>0$,
\[
 \max_{i,j\in S,\ i\ne j}\PP(p_i\le T,\ p_j\le T)
 \le 4\exp\left\{-\frac{\big((1-r)x-O_L(\log H/x)\big)^2}{1+\rho_*}\right\}
 =o(H^{-D}F(c)).
\]
Indeed, $z(T)=x+O_L(\log H/x)$. One of four signed sums of centered
scores must exceed $2(z(T)-rx)$ and each has variance at most $2(1+\rho_*)$.
The Gaussian tail exponent strictly exceeds $(1-r)^2x^2/2$ by a fixed
multiple of $x^2$, which dominates $\log H$. For $s=1$ omit pair events.
By (3.6) applied with twice the weights, the probability that the null count
at some $t_j$ is at least $j/2$ is $O(Hq^\eta)=o(F(c))$.

Off the latter event, if $p_i\le\beta$ for a signal and $\Sg$ fails to
select it, some $j$ other labels have p-values at most $t_j$. This includes
the case of another smallest label, by taking $j=1$. The same conclusion
holds if BH selects $i$ with $p_i>\beta$, by taking the crossing rank
minus one, and then $p_i\le t_j$ as well. In either case $j<2s$ and another
signal is among the $j$ labels. For $j\le2s$, all quantiles defining
$h_{j+2}$ equal $x+O_K(\log H/x)$, so $t_j\le T$ on choosing $L$ large
enough, by the normal tail bounds. Here $2s<m-1$ eventually. For each signal the pair bound and the inclusions give selection
probability $F(\beta)+o(F(c))$ for either Gaussian rule. The chance of
BH selecting that signal with p-value above $\beta$ is $o(F(c))$.

\bhead{Restricted classes.}
In the class with the proportional FDR bound, let $R$ denote the total number of rejections and set
$J_i=\indi\{i\text{ selected}\}/(R\vee1)$. Under the Gaussian power law,
reweight by $1/f(p_i)$ for a signal $i$. This gives a probability law
with that coordinate uniform, since $f>0$ is its marginal density. The
other coordinates are unrestricted and external randomization is unchanged.
Designating $i$ as the only null gives $\E[J_i/f(p_i)]\le\beta$.
Under the original law, $R>2s$ implies false discovery proportion above
$1/2$, so its probability is at most $2q$. Consequently
\[
 \PP(i\text{ selected},\ p_i>T)\le2q+2s\beta f(T)=o(F(c)).
\]
Here $f(T)\le 2f(c)H^{-Lr/2}$, $cf(c)\le F(c)$ and we increase $L$ so
$Lr/2>K+1$. The same negligible tail holds under BH containment by the
preceding paragraph, without the extra FDR assumption.

Apply (3.1) conditional on $p_i\le T$, multiplying by the conditioning
probability. The focal term is at most $\sum_k d_k/k$. The cost of
nulls is $O(q)$, and the last maximum is at most $\max(c,d_m)$.
Each other signal below $T$ costs at most the pair probability. Above
$T$ its cost is at most $H^{-L}F(T)$ since $g(t)\le c/t$. Integrating
the density estimate after (3.11) gives $F(T)=O(H^{L(1-r/2)}F(c))$.
Thus all these other costs together are $o(F(c))$. For a deterministic
rule condition instead on selecting $i$ with $c<p_i\le T$. Its own cost
is at most half the event probability, so this event has probability
$o(F(c))$. This proves both restricted upper bounds.

For matching lower bounds use BY and the randomized construction in
Proposition 1, adding labels only when $p_i\le\beta$. These rules meet both
restrictions and keep all BY labels. The truncated sum over the first
$\lfloor H\rfloor$ bins still has equivalent $C_rF(c)$ by the same dominated
convergence argument as in Theorem 2.

\bhead{Broad class.}
For randomized decisions (3.1) gives at most
$s\sum_k d_k/k+O(q)+d_m$ for the probability of any discovery.
For deterministic decisions consider the event of a discovery with
all signal p-values above $c$ and at most one at or below $T$.
On this event the sum of the early signal weights is at most
$1/2+sH^{-L}$. Conditioning (3.1) on the event gives probability
$O(q+d_m)=o(F(c))$. Its exclusions cost at most $sF(c)$ plus the negligible
pair events. For the reverse bounds, return all labels whenever the
corresponding restricted lower-bound rule makes any discovery and return
none otherwise. This preserves the global-null guarantee. The probability
of at least one of the $s$ signal triggers is bounded below by their summed
probabilities minus the pair bound summed over all pairs, since each trigger
uses $p_i\le\beta$. This proves the two equivalents.\finish

Returning all labels can have large FDR under partial nulls. This
construction explains the factor $s$ in the broad class.

\section{Power with many signals}\label{sec:many}
\subsection{A decreasing nominal level}

The next result quantifies the loss from calibration near the BH threshold when the number of signals diverges. The assumptions are needed for power only. Both results in this section concern the real-arithmetic scores-only, correlation-bound and dense-matrix implementations in Section~\ref{sec:bins}, with the particular information requirements stated in each theorem.

Let \(q\downarrow0\), \(m\to\infty\), \(m\le q^{-a_0}\) for a fixed \(0<a_0<16/9\). Let \(s\to\infty\) be the number of nonnulls, \(s\le m\), with index set \(S\). Put \[
 L_q=\log(1/q),\qquad T=\log(m/(qs)),\qquad x_*=x(s),\qquad p_*=\Phi(c_0)
\] for a fixed real \(c_0\). Each nonnull has mean \(x_*+c_0\) in a right test or absolute mean \(x_*+c_0\) in a two-sided test, for all sufficiently small $q$. Assume \[
                     \sum_{i,j\in S}|\Sigma_{ij}|\le C s .                     \tag{4.1}
\] There is no further condition on the null rows beyond compatibility with the covariance model. In particular, the signals can be sparse and the nulls highly correlated. Use the default bins and pilot, or the same first bin with \(O(H)\) geometric cells of ratio at most 2 and \(\gamma=1-c_\gamma H^{-1/4}\) for \(c_\gamma\) bounded above and bounded away from zero, eventually. Neither the true matrix nor its estimation is needed for the bounded version.

\textbf{\color{teal}Theorem 3 (many signals, decreasing level).} With the exact matrix or any valid common bound, and for either choice in step 3, \[
            \Pr\{A_\gamma\subseteq A\subseteq A_1\}\longrightarrow1.           \tag{4.2}
\] If in addition \(\log m\asymp L_q\) and \(s\ge m^\nu\) for fixed \(\nu>0\), write \(\mathcal P(F)=\mathbb E|F\cap S|/s\). Then \[
\begin{aligned}
 \mathcal P(A_1)-\mathcal P(A)&=o(1/x_*),\\
 \mathcal P(A_1)-\mathcal P(A_{1/H})
      &=\phi(c_0)\,\log H/x_*+o(1/x_*).
\end{aligned}                                                               \tag{4.3}
\] Thus the first power-loss term from the BY correction disappears in this model. This does not assert dominance over BH, a minimax guarantee or a sharp boundary at \(16/9\).

The proof is in Appendix~\ref{sec:manyproof}.

\subsection{A fixed nominal level with correlation information}

\textbf{\color{teal}Theorem 4 (fixed level).} Let \(0<q\le1/2\) be fixed. The true nulls have mean zero. The signals have common magnitude \(\theta>0\) (positive in right tests) and fraction \(\pi_m\to\pi\in(0,1]\). Suppose for a fixed \(\delta>0\) that \[
             \sum_{i,j=1}^m|\Sigma_{ij}| \le C m^{2-\delta}.                  \tag{4.4}
\] Use the known-correlation version with default pilot and bins. Then the default output and BH have the same positive limiting power, whereas BY power tends to zero. This conclusion also holds with only a guaranteed \(\lambda_m\le C m^{-\epsilon}\) for some \(\epsilon>0\) in the bounded version. For the prefix output additionally require the row-wise condition \(\max_i\sum_j|\Sigma_{ij}|\le C m^{1-\delta}\) or the stated vanishing bound \(\lambda_m\). The result does not assume independence of null and nonnull coordinates.

The proof is in Appendix~\ref{sec:fixedproof}.

\section{A paired benchmark}\label{sec:study}
\subsection{Inputs, estimands and designs}
Each method saw the same score vector within a realization. The decisions
were made without true-null labels. The versions using $\Sigma$ received the true
correlations or their exact group representation. No method used estimated
correlations. The settings in Table~\ref{tab:designs} were fixed for this
run. The protocol is distributed with the article. It was not publicly
preregistered. All methods used $q$ without choosing a pilot, method or
likelihood scale on the reported realizations.

\begin{table}[htbp]
\centering\small
\caption{The twelve designs receiving equal weight in the panel.}
\label{tab:designs}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrl@{}}
\toprule
Design & Tail & Signals & Magnitude & Correlation structure\\
\midrule
D01 & Two & 1 & $z(\beta)$ & Independent\\
D02 & Two & 1 & $z(\beta)$ & Signed factor, $0.8$\\
D03 & Two & 10 & 3 & Independent\\
D04 & Two & 10 & 3 & Independent blocks of 10, within-block $0.7$\\
D05 & Two & 30 & 3 & AR(1), $-0.6$\\
D06 & Two & 50 & 3 & Signed factor, $0.8$\\
D07 & Two & 20 & 3 & Gram matrix of 100 directions in $\mathbb R^6$\\
D08 & Two & 90 & 2.5 & Independent\\
D09 & Two & 90 & 3.5 & Independent\\
D10 & Right & 10 & 3 & AR(1), $0.5$\\
D11 & Right & 10 & 3 & AR(1), $-0.6$\\
D12 & Right & 20 & 2.5 & Factor loadings $-0.72$ and $0.40$\\
\bottomrule
\end{tabular*}
\ffoot{Each design uses $m=100$, $q=0.05$ and 20 batches of 400 vectors.
Signals occupy the first labels with alternating signs starting positive
for two-sided tests, and positive signs for right tests. All true means
under the null equal zero. AR(1) has entries $\rho^{|i-j|}$. The signed
factor has matrix $0.2I+0.8vv^\top$ with $v_i=(-1)^{i-1}$.
D07 normalizes independent standard Gaussian rows once, seed 8424961.
D12 gives the two loadings in signal, null order. The block in D04
contains all ten signals.}
\end{table}

The panel includes dense cases motivated by the Gaussian comparisons
in~\cite{Ramdas}. The signed factor is adverse for some choices of
signal signs, but in a two-sided problem changing both row signs and the
corresponding means leaves absolute scores invariant. D02 and D06
therefore also describe sign-aligned equicorrelation. D07 tests a
singular design. D10 triggers the known nonnegative shortcut, and four
other designs trigger the known independence shortcut. The scores-only
method receives no such indication.

Two global-null controls N01 and N02 have the designs of D02 and D11
respectively, each with 20 batches of 500 realizations. S01 and S02
have $m=1000$, $q=10^{-4}$ and one positive signal at $z(\beta)$ in
two-sided tests, with 20 batches of 200 draws each. S01 is independent.
S02 uses alternating loadings $+0.72,-0.72$.

The F20 example uses Dobriban's construction~\cite{Dobriban} with
$m=20{,}000$, two-sided tests and $q=0.01$. With a standard normal
factor $Y$ and independent standard normal residuals $W_i$, independent
of $Y$, write $Z_i=\mu_h+\ell_hY+\sqrt{1-\ell_h^2}W_i$ in group $h$.
The three groups have
\[
  (n_h,\mu_h,\ell_h)=(19{,}200,0,0.30),\quad
              (200,2.4,-0.30),\quad (600,4.4,-0.72).
\]
In each of 100 independent batches sample the factor once in each of
200 equiprobable normal strata, independently within strata, then generate
all residuals. This design challenges the rank choice in a problem with
many nonnulls. Neither the means nor the factor value are given to a
testing method. The group representation encodes the signed correlation
matrix and, in this design, also distinguishes groups with different
signal prevalences. The algorithms use the group labels only for
covariance calculations.

\bhead{Measurement.}
The primary run uses $144{,}000$ vectors. For each vector we record
false and true discoveries $V,T$ and use $V/((V+T)\vee1)$ for FDP
and $T/s$ for power when $s>0$. These quantities are averaged over vectors,
including empty results. For a contrast we difference the two outcomes
within each vector, then use the sample standard deviation of independent
batch means divided by the square root of the batch count. This respects
the F20 stratification. For the equal-weight panel the variance estimate
is the sum of the twelve design variance estimates divided by $12^2$.
These Monte Carlo standard errors (MCSEs) measure simulation variation
at the fixed designs. They do not measure uncertainty about which
designs are relevant in an application.

\subsection{Power differences and their scope}
\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{2pt}
\caption{Paired power differences in percentage points.}\label{tab:paired}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Rank, scores only minus}&\multicolumn{2}{c}{Rank, known design minus}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Design & BY & Anchored BY & Fithian--Lei dBH & Lee--Ren e-BH-CC \\
\midrule
D01 & +15.40\,{\scriptsize\color{grey}(0.44)} & +15.40\,{\scriptsize\color{grey}(0.44)} & +0.10\,{\scriptsize\color{grey}(0.03)} & +0.79\,{\scriptsize\color{grey}(0.11)} \\
D02 & +16.04\,{\scriptsize\color{grey}(0.32)} & +16.04\,{\scriptsize\color{grey}(0.32)} & 0.00\,{\scriptsize\color{grey}(0.00)} & +0.19\,{\scriptsize\color{grey}(0.05)} \\
D03 & +8.57\,{\scriptsize\color{grey}(0.09)} & +8.57\,{\scriptsize\color{grey}(0.09)} & +0.63\,{\scriptsize\color{grey}(0.03)} & +11.10\,{\scriptsize\color{grey}(0.12)} \\
D04 & +7.36\,{\scriptsize\color{grey}(0.09)} & +7.36\,{\scriptsize\color{grey}(0.09)} & $-$4.72\,{\scriptsize\color{grey}(0.14)} & +11.21\,{\scriptsize\color{grey}(0.20)} \\
D05 & +7.67\,{\scriptsize\color{grey}(0.10)} & +7.67\,{\scriptsize\color{grey}(0.10)} & $-$1.12\,{\scriptsize\color{grey}(0.02)} & +10.13\,{\scriptsize\color{grey}(0.14)} \\
D06 & +0.28\,{\scriptsize\color{grey}(0.01)} & $-$0.26\,{\scriptsize\color{grey}(0.02)} & $-$3.48\,{\scriptsize\color{grey}(0.16)} & +16.96\,{\scriptsize\color{grey}(0.29)} \\
D07 & +7.18\,{\scriptsize\color{grey}(0.07)} & +7.18\,{\scriptsize\color{grey}(0.07)} & $-$3.06\,{\scriptsize\color{grey}(0.09)} & +12.93\,{\scriptsize\color{grey}(0.16)} \\
D08 & +0.96\,{\scriptsize\color{grey}(0.05)} & $-$0.31\,{\scriptsize\color{grey}(0.05)} & +0.59\,{\scriptsize\color{grey}(0.02)} & +15.10\,{\scriptsize\color{grey}(0.07)} \\
D09 & +10.10\,{\scriptsize\color{grey}(0.04)} & $-$1.12\,{\scriptsize\color{grey}(0.04)} & +0.04\,{\scriptsize\color{grey}($<\!.01$)} & +1.40\,{\scriptsize\color{grey}(0.02)} \\
D10 & +9.46\,{\scriptsize\color{grey}(0.10)} & +9.46\,{\scriptsize\color{grey}(0.10)} & $-$0.41\,{\scriptsize\color{grey}(0.02)} & +10.39\,{\scriptsize\color{grey}(0.12)} \\
D11 & +9.61\,{\scriptsize\color{grey}(0.10)} & +9.61\,{\scriptsize\color{grey}(0.10)} & $-$1.83\,{\scriptsize\color{grey}(0.07)} & +9.58\,{\scriptsize\color{grey}(0.15)} \\
D12 & +4.17\,{\scriptsize\color{grey}(0.07)} & +4.17\,{\scriptsize\color{grey}(0.07)} & $-$2.89\,{\scriptsize\color{grey}(0.10)} & +9.84\,{\scriptsize\color{grey}(0.18)} \\
\midrule
Panel & +8.07\,{\scriptsize\color{grey}(0.05)} & +6.98\,{\scriptsize\color{grey}(0.05)} & $-$1.35\,{\scriptsize\color{grey}(0.02)} & +9.13\,{\scriptsize\color{grey}(0.04)} \\
F20 & +2.19\,{\scriptsize\color{grey}(0.01)} & +2.19\,{\scriptsize\color{grey}(0.01)} & $-$0.63\,{\scriptsize\color{grey}(0.02)} & +12.71\,{\scriptsize\color{grey}(0.04)} \\
\bottomrule
\end{tabular*}
\ffoot{A positive entry favors rank calibration. Parentheses give the MCSE
of the paired difference. Zero with zero MCSE means identical observed
power in every batch up to floating-point accuracy. All pairwise contrasts,
including FDR differences, are in the electronic supplement.}
\end{table}

The gain from the full scores-only rule over $\Sg$ was $5.53$ points
on the panel. Almost all of the gain over BY in D02 already came from
$\Sg$. In D09 the singleton rule gave the BY result, and the full
procedure gained $10.10$ points. D06 and D08 show the limits of calibrating
with a worst-case bound on changes of evidence. Their scores-only gains
over BY were less than one point. In D08 the known version simply returns
BH. The difference between the two calibration rows includes the grid,
pilot and analytic shortcuts as well as the correlation information.

Compared with dBH, known-design calibration lost $1.35$ points on the
panel (paired MCSE $0.023$) and had an estimated FDR lower by $0.26$
points. Its largest power loss was in D04, where all signals belong to a
single block. It gained $9.13$ points over Lee--Ren e-BH-CC on average
(paired MCSE $0.044$). These comparisons do not isolate the effects of
the BY requirement or BH containment. A procedure free to go beyond BH
can exceed BH power, as dBH did in D06. In particular, the
arbitrary-dependence upper bounds in Section~\ref{sec:one} cannot be
used to predict the performance of dBH or e-BH-CC given $\Sigma$.

In F20, known-design calibration gained $18.74$ points over BY and
lost $0.63$ points to dBH (paired MCSE $0.017$ for the latter). The
scores-only rule gained $2.19$ points over BY. Table~\ref{tab:head}
gives a direct BH FDR estimate of $1.017\%$ with MCSE $0.022$ points,
so this estimate alone does not resolve the difference from $1\%$.
The supplementary conditional calculation (5.1) gives $1.0252\%$
with MCSE $0.0053$ points for BH and $0.0964\%$ with MCSE $0.0008$
points for BY. These are Monte Carlo estimates at this dimension.
Dobriban's rigorous large-dimension result~\cite{Dobriban} is a
separate statement.

\subsection{Diagnostics at very small levels}\label{sec:rare}
The sparse examples illustrate a difference between power and FDR
estimation. At $q=10^{-4}$, 4,000 vectors per design suffice to see
large power differences, yet a single false discovery can move the
empirical FDR past its nominal target. We retained the original estimates
and added two exploratory checks after observing this lack of precision.
These checks use the simulated truth only in sampling or evaluating
outcomes. Neither changes the methods or the headline power estimates.

\bhead{Importance sampling for all ten methods.}
In each sparse design, sample from the original model with probability
$\epsilon=0.05$. Otherwise pick a true null $i$ uniformly. Draw its
p-value with density $h(p)/(\beta H_{10m})$, where $h(p)=1/k$ for
$(k-1)\beta<p\le k\beta$, $1\le k\le10m$, and zero elsewhere.
Give its corresponding score a fair sign, and replace the original
score vector by $Z+\Sigma_{\cdot i}(Z'_i-Z_i)$. The residual independence
from Section~\ref{sec:cost} shows that the remaining conditional law is
unchanged. Since each original true-null p-value is uniform, the mixture
density relative to the target is
\[
  L(Z)=\epsilon+\frac{1-\epsilon}{m_0\beta H_{10m}}
                           \sum_{i\in\mathcal H_0} h(p_i).
\]
Use the ordinary average of $\fdp/L$ under this mixture, without dividing
by the observed average weight. It is unbiased, since $L\ge\epsilon$.
All ten procedures are paired on 50 further batches of 400 draws per
design. Independent auxiliary uniforms are retained for pruning.

\bhead{Integrating out one null.}
For BH, BY and base e-BH an alternative check is possible. Given $Y$
the folded null scores are independent and identically distributed and
independent of the signals in the sparse and F20 models. Force one fixed
null to pass and compute the largest rank $K$ on the remaining observations
with that forced hit. If the evidence threshold at rank $k$ is $a_k$ and
$G_y(t)$ is the folded null survival probability at $t$ conditional on
$Y=y$, then
\[
             \fdr=m_0\E\{G_Y(a_K)/K\}. \tag{5.1}
\]
Indeed the fixed null is rejected exactly if it passes at $K$, and on that
event the realized rank equals $K$. Integrate the omitted score and use
exchangeability. For absolute loading $\ell$,
$G_y(t)=Q((t-\ell y)/\sqrt{1-\ell^2})+Q((t+\ell y)/\sqrt{1-\ell^2})$.
For e-BH, $a_k$ solves $e(a_k)=1/(\beta k)$.

For S01 the null survival probabilities are unconditional and (5.1)
gives the exact BH and BY rates. For S02 we draw one factor uniformly
in each of 200 equal intervals of $[-10,10]$ per independent batch,
weight the integrand by the normal density and interval width, and
repeat for 100 batches. The omitted FDR is at most $2Q(10)$ since
the conditional expectation of FDP is bounded by one. These calculations
resolve the very small e-BH rates for which the mixture yielded zero
or one positive observation. For F20 we evaluate (5.1) for BH and BY
on the original stratified batches. The diagnostic rates are reported
separately from Table~\ref{tab:head}.

\section{Implications and limitations}\label{sec:discussion}
Our main comparison concerns what is gained by restricting the joint
law to Gaussian scores while declining to specify the correlations.
A practitioner who wants a deterministic rule, has reliable Gaussian
marginals \emph{and} a joint Gaussian model, and must keep every BY
discovery can use the scores-only implementation. A practitioner who
knows the design can instead use its signed correlations. In the latter
case dBH is a strong competitor. In the panel it had higher average power
and invoked randomized pruning on 197 of 96,000 realizations. The
corresponding F20 count was 759 of 20,000. These counts measure calls to pruning.

The guarantee requires the joint model. Marginal normality, an estimated
correlation matrix with no deterministic error bound or a pilot chosen
for its realized power is insufficient for the argument. The negative
control in Section~\ref{sec:single} shows why uniform null p-values alone
are insufficient. The power separation assumes the competitor will keep
the BY discovery event. It does not exclude other procedures, such as
Bonferroni, that sacrifice that requirement. The many-signal theorems
use different regimes from the one-signal result. They do not imply that
dense or strongly dependent data must exhibit large finite-sample gains.

On fresh block data, refining the integral gained $1.89$ power points,
leaving a $2.60$ point gap to dBH. Appendix~\ref{sec:refine} accounts
for the losses and explains why raising the pilot can reduce power.

\bhead{Reproducibility.}
The archive contains the code, protocol, paired discovery counts and test logs.
All finite analytic comparisons in Table~\ref{tab:cert} use real-ball
arithmetic. The algorithms and benchmark use ordinary floating point.
Their tests check selected cases and numerical agreement, without
certifying floating-point behavior for every input. The manuscript's
validity claims concern the mathematical rules.

\begin{samepage}\bhead{AI disclosure.}
Erdit Hoxha selected and directed the project. OpenAI Codex (GPT-6),
including parallel agents in the preceding research, developed the
arguments, manuscript and verification code. Codex combined the
results and implemented and ran the comparisons reported here.
Independent human review is pending. Neither independent replication
nor a priority determination is claimed.\end{samepage}

\clearpage
\appendix

\section{Known correlations specified by groups}\label{sec:group}

Suppose the \(m\) labels have known groups \(g(i)\in\{1,\ldots,g\}\) of sizes \(n_h\), and \(\Sigma_{ij}=P_{g(i),g(j)}\) for distinct $i$ and $j$. Here \(P_{hh}\) is the correlation between distinct members of group $h$. Marginal variances remain one. Test means need not be constant in any group. With \(|P_{hh}|\le1\), validity of the symmetric correlation model is equivalent to positive semidefiniteness of \[
       \operatorname{diag}(1-P_{hh})+
                   \operatorname{diag}(\sqrt{n_h})P\operatorname{diag}(\sqrt{n_h}).
\] Indeed this is the covariance on normalized group indicators. Each within-group sum-zero contrast has eigenvalue \(1-P_{hh}\).

Sort the raw scores once within each group. For all candidates of a given sign and group \(g_0\) in a pivot cell \([a',d']\), and an integration cell \([a,d]\), every nonpivot score in group $h$ moves by an amount in the interval \[
      [l_h,r_h]=sP_{g_0h}[x(d)-x(a'),x(a)-x(d')],
\] with endpoints put in increasing order. On the first integration cell one may simply take \(L=M=1,U=m\). For each remaining pair of cells consider a cutoff \(c=x(\alpha k)\) with \(\alpha=1/H\) or \(\gamma\). In a right test the lower and upper possible hit counts for group $h$ use the numbers of scores above or equal to \(c-l_h\) and \(c-r_h\), respectively. For two-sided tests use the following counts on the original observations in $h$. \[
\begin{aligned}
 n_h^-(k)&=\#\{Z_j\ge c-l_h\}+\#\{Z_j\le -c-r_h\},\\
 n_h^+(k)&=\min\{n_h,\#\{Z_j\ge c-r_h\}+\#\{Z_j\le-c-l_h\}\}.
\end{aligned}
\] The two events counted in the first line are disjoint since \(c>0\). The upper bound is capped at group size to handle overlap. In these formulas the index under the count ranges only over members of group $h$. Temporarily include the pivot in the group counts as though it moved with that group's slope. Forcing it to be a hit instead can add at most one to the count and cannot decrease it. Consequently the forced count at rank $k$ is bracketed by two nondecreasing functions \[
       n^-(k)=\max(1,\textstyle\sum_h n_h^-(k)),\qquad
       n^+(k)=\min(m,1+\textstyle\sum_h n_h^+(k)).
\]

Starting at \(k=m\), iterate \(k\leftarrow n^+(k)\). Every iterate is an upper bound on the forced rank, by induction using monotonicity. A fixed point of the analogous lower iteration is a passing rank. If a lower iteration stops before convergence, credit only a rank \(j\) checked to have \(n^-(j)\ge j\), or use 1. One can then also credit \(n^-(j)\) itself since the map is nondecreasing. The lower pilot bound can be increased to the lower BY bound if needed. The cost proof now applies without change. The iteration limit affects tightness, never validity.

There are \(O(gG^2)\) combinations of sign, group and bin pair. Each count uses binary searches in the $g$ sorted lists. With a fixed iteration limit \(I\) the running time is \(O(m\log m+Ig^2G^2\log m+g^3)\) including the small matrix check. Auxiliary memory is \(O(m+g^2G^2)\) when only occupied pivot cells are tabulated. Thus for fixed $g$ the default grouped route has the order of a sort and uses linear space. The software sets \(I=24\) and uses a geometric ratio at most 1.6. Its finite-sample guarantee is Theorem 1. Theorems 3 and 4 use the bounds in Section~\ref{sec:bins}. Their power conclusions are not asserted for this grouped approximation.

\section{Proof of Theorem 3}\label{sec:manyproof}
\subsection*{B.1. Concentration and the observed ranks}

For two centered standardized normal variables of correlation \(\rho\), the covariance of two square-integrable functions of the respective variables is bounded in absolute value by \(|\rho|\) times the product of their standard deviations. Indeed, the orthonormal Hermite expansions of the centered functions give the sum of products of their coefficients at degrees \(n\ge1\) times \(\rho^n\). The cross moments follow by comparing coefficients in \(\mathbb E e^{tZ-t^2/2} e^{vW-v^2/2}=e^{\rho tv}\). The Hermites span Gaussian \(L^2\) since a function orthogonal to all polynomials has an entire Gaussian-weighted Laplace transform with all derivatives zero at the origin, hence zero Fourier transform. Cauchy--Schwarz proves the bound, also by continuity or direct Cauchy--Schwarz at \(|\rho|=1\).

It follows from (4.1) that a count among signals at a common evidence threshold with individual hit probability \(p\) has variance at most \(Cs p(1-p)\). All these marginal probabilities agree after sign alignment. We will use Chebyshev's inequality. Write \(\eta=H^{-1/4}\) and \(N\) for the number of signals with evidence at least \(x_*\). Then \(N/s\to p_*\) in probability. The expected fraction of signals in the band \(x_*\pm C_1\log H/\sqrt{L_q}\) is \(O(\log H/\sqrt{L_q})=o(\eta)\) for every fixed \(C_1\), by the bounded marginal densities and \(H=O(L_q)\). Thus its size is \(o_P(\eta s)\) by Markov's inequality.

For later use, the elementary Gaussian tail bounds \[
  \phi(x)\,x/(1+x^2)\le Q(x)\le\phi(x)/x,\qquad x>0
\] follow by one integration by parts. They imply \(Q^{-1}(e^{-w}/b)=\sqrt{2w}+O(\log w/\sqrt w)\) for \(w\to\infty\) and a derivative in \(w\) equal to \(Q(x)/\phi(x)\le 1/x\). In particular \(x(v)=x_*+O_K(\log H/\sqrt{L_q})\) for \(sH^{-K}\le v\le 10s\) and every fixed \(K\), whenever the argument is defined for small $q$. We sometimes extend \(x(v)\) up to a fixed multiple of \(m\) using the same formula.

For \(k\ge s\) the number of nulls with \(p_i\le\beta k\) is at most \(H^{-1/2}k\) simultaneously, with probability \(1-O(qH^{3/2})\). To see this, group ranks into dyadic ranges and use Markov at the larger endpoint, using the smaller endpoint in the denominator. The same bound with \(k=s\) covers all smaller ranks. Hence \(R_1\le 2s\) with probability tending to one. A rank \(\lfloor p_*s/4\rfloor\) passes even at BY with probability tending to one by the band estimate. At ranks between this rank and \(2s\), thresholds for all three procedures lie in that band. Consequently \[
               B,\ R_\gamma,\ R_1=N+o_P(\eta s)                               \tag{B.1}
\] where each of the three variables satisfies this estimate. Every candidate in \(A_\gamma\setminus A_{1/H}\) then has \[
         c_1 s/H\le u_i\le\gamma R_\gamma\le2s,\qquad D_i=R_\gamma
\] with some fixed \(c_1>0\). Its entire pivot bin in bounded mode lies within \([c_1 s/(2H),4s]\). We now check costs simultaneously for these candidates.

\subsection*{B.2. The central and upper cells}

Write an integration cell as \([\ell,r]\). For both modes the change in any unforced evidence used to bound the ranks is no larger than the maximum endpoint separation between that cell and the pivot or its bin, since \(|\Sigma_{ij}|\le1\). This statement applies to the mathematical interval envelopes. The first cell \([0,1/(10H)]\) costs at most \(1/(10H)\) because both reciprocal prices are at most one and \(q<1/2\) eventually.

Fix a sufficiently large constant \(K\) to be specified below. For cells with \(sH^{-K}\le\ell\le4s\) and positive left endpoint, the separation is \(O_K(\log H/\sqrt{L_q})\). Both lower ranks \(L,M\) of Section~\ref{sec:bins} are at least \(N-o_P(\eta s)\) uniformly. Indeed, count signals above \(x_*+C_2\log H/\sqrt{L_q}\) with a sufficiently large \(C_2\). Their number is \(N-o_P(\eta s)\) and at least \(c_1s\) with probability tending to one. Their minimum shifted evidences still clear the BY cutoff at their own count. Forcing one index cannot reduce this lower bound. The argument also applies to the common ordered-score lower bound.

The upper BY rank \(U\) on each such cell is less than \(2s\) with probability tending to one. On cells with \(\ell>4s\), we claim that \(U<H\ell\) simultaneously. In the latter case a passing upper rank \(k\ge H\ell\) would have \(k>2s\) and the maximum shift would be at most \[
          x_* - x(2k/H)+O(\log H/\sqrt{L_q}),
\] using \(r\le2\ell\le2k/H\) and the bound on the pivot. For either type of failure, at least \(k-1-s\ge k/3\) nulls would have unshifted evidence at least \(x(k/H)\) minus the appropriate maximum shift. The subtraction of one accounts for the forced pivot. Write \(a=\log(m/k)/L_q\in[0,a_0]\). Dividing by \(\sqrt{2L_q}\), the respective lower bounds on this threshold are \[
       \sqrt{1+a}-o(1),\qquad 2\sqrt{1+a}-\sqrt{1+a_0}-o(1).
\] Both exceed \(\sqrt a+\epsilon\) for fixed \(\epsilon>0\) and small q, uniformly. For the second use \(\min_{a\ge0}(2\sqrt{1+a}-\sqrt a)=\sqrt3\) and \(a_0<2\). At each such threshold the marginal null tail is at most \(2(k/m)q^{\epsilon^2}\). For simultaneous control group the possible $k$ dyadically. Use the decreasing threshold \((\sqrt{\log(m/k)/L_q}+\epsilon)\sqrt{2L_q}\) at the larger endpoint and the smaller count in Markov's inequality. The failure probability is \(O(Hq^{\epsilon^2})\). This proves both assertions without a union over labels.

Thus in the central cells the baseline part costs at most \(2s/[H(N-o_P(\eta s))]=O_P(1/H)\). The extra charge there is at most \(u_i/(N-o_P(\eta s))\). In the upper cells the baseline has no support and \(u_i<\ell\).

\subsection*{B.3. The small cells}

The issue is that pushing the candidate far out along its line can erase many of its supporting discoveries. A constant lower bound on the \emph{fraction} of hits over the entire line is not available. The following integrable lower bound suffices.

Choose \(a_1\) strictly between \(a_0\) and \(16/9\). There are constants \(0<b'<b''<b_1<1\) such that, for \(0\le y\le a_1\), \[
          \sqrt{1+b_1y}+\sqrt{1+y}-2\le\sqrt{b'y}.                            \tag{B.2}
\] Indeed at \(b_1=1\) the left side divided by \(\sqrt y\) extends continuously by zero and is \(2\sqrt y/(\sqrt{1+y}+1)<1\) up to \(a_1\). Choose \(b_1\) sufficiently close to 1, then choose \(b',b''\) between the squared maximum and \(b_1\). Fix \(K\) so large that \(K(1-b_1)>7\).

For \(1/(10H)\le\ell<sH^{-K}\) put \(w=\log(s/\ell)\) and \(k=\lfloor s e^{-b_1 w}\rfloor\). Then \(w\ge K\log H\), \(w/T\le a_1\) eventually, and \(s e^{-b_1 w}=\ell e^{(1-b_1)w}\ge H^{K(1-b_1)-1}/10\). In particular \(k\ge s e^{-b_1 w}/2\). The maximal shift is at most \(x(\ell)-x_*+O(\log H/\sqrt{L_q})\). A sufficient condition for the lower BY rank to reach $k$ is that at least k signals have observed evidence above \(x(k/H)\) plus this shift bound. The required threshold minus the magnitude of the signal mean is at most \[
     \sqrt{2T}\left[\sqrt{1+b_1w/T}+\sqrt{1+w/T}-2\right]
          +O\left(1+\frac{\log T}{\sqrt T}\right).
\] This follows from the tail bounds and \(\log H=O(\log T)\), using \(k\ge s e^{-b_1 w}/2\). By (B.2) this is at most \(\sqrt{2b'w}+O(1)\). The chance of exceeding this threshold in the signal direction is at least \(e^{-b''w}\) for large $w$, by the lower normal tail bound. The expected count is at least \(s e^{-b''w}\), eventually at least \(2k\). By the variance bound in Appendix B.1 the failure probability is at most \(C/(s e^{-b'' w})\) per cell. Summing over \(O(H)\) cells costs \(O(H^{2-K(1-b_1)})\). The same deterministic count works for every candidate and all compatible slopes.

On the resulting event both \(L,M\ge k\) in each small cell. Since \(r\le2\ell\), their combined charge is bounded by \[
         \frac{C}{s}\int_0^{2sH^{-K}} (s/v)^{b_1}\,dv
                     =O(H^{-K(1-b_1)}).
\] Combining the cells gives, uniformly on \(A_\gamma\setminus A_{1/H}\), \[
            \widehat C_i\le
       \frac{\gamma R_\gamma}{N-o_P(\eta s)}+O_P(1/H)
           =\gamma+o_P(\eta)<1
\] with probability tending to one. All required ranks for the pilot are then at most \(R_\gamma\). This proves (4.2), including the prefix version.

\subsection*{B.4. Comparing power}

When \(\log m\asymp L_q\) and \(s\ge m^\nu\), the preceding events can be taken with failure probability \(o(1/x_*)\). Indeed use signal counts at the two deterministic band endpoints with tolerance \(sH^{-1/3}\), whose failure probability is \(O(H^{2/3}/s)\) by Chebyshev. Their expectations divided by s differ from \(p_*\) by \(O(\log H/\sqrt{L_q})=o(H^{-1/3})\). The null and small-cell errors displayed above are \(o(H^{-1/2})\). Hence \(R_a/s=p_*+O(H^{-1/3})\) for \(a\in\{1/H,\gamma,1\}\) outside this exceptional set.

Bracketing the random thresholds by the resulting deterministic ones for each signal, and using the derivative bound of Appendix B.1, gives \[
 x\big(a s(p_*+O(H^{-1/3}))\big)
   =x_*-\frac{\log(a p_*)}{x_*}+o(1/x_*).
\] For clarity, \(Q(x)/\phi(x)=1/x+O(x^{-3})\) and the log interval is \(O(\log H)\), so the error from replacing the derivative by \(1/x_*\) is \(O((1+\log H)^2/x_*^3)\). The reverse tail for two-sided testing is negligible. Taylor expansion and \((\log H)^2=o(x_*)\) now give \[
 \mathcal P(A_a)=p_*+\phi(c_0)\frac{\log(a p_*)}{x_*}+o(1/x_*).
\] The sandwich (4.2) with the quantitative exceptional probability and \(\log\gamma=o(1)\) proves (4.3).

\section{Proof of Theorem 4}\label{sec:fixedproof}
Write \(F_m(t)=(1-\pi_m)t+\pi_m G(t)\), where \(G\) is the signal p-value distribution. The signal density on \((0,1)\) is \(e^{-\theta^2/2}\exp(\theta Q^{-1}(t))\) for right tests, or \(e^{-\theta^2/2}\cosh(\theta Q^{-1}(t/2))\) for two-sided tests. It is positive, strictly decreasing and diverges at zero. Consequently \(F_m(a q r)=r\) has a unique positive solution \(r_m(a)<1\) for \(a\) near 1 and large $m$. Its derivative in $r$ on the left is strictly less than 1 at that solution by strict concavity and the value zero at zero. The roots converge as \(a\to1\) and \(m\to\infty\) to the analogous root \(r_*>0\) with \(\pi_m\) replaced by \(\pi\). In particular the derivative gap is bounded away from zero there.

Write \(\eta=H^{-1/4}\), \(\gamma=1-c_\gamma\eta\) eventually, and \(r_0=r_m(\gamma)\). The empirical p-value cdf differs uniformly from \(F_m\) by \(O_P(m^{-\delta/5})\). Indeed its pointwise variance is \(O(m^{-\delta})\) by the covariance inequality of Appendix B.1. Apply Chebyshev at a grid of \(O(m^{\delta/5})\) population quantiles spaced at most \(m^{-\delta/5}\) in probability, then use monotonicity. The root separation on compact intervals away from zero and the derivative gap now give \(R_\gamma/m=r_0+o_P(\eta)\), uniformly also after forcing any one observation, and \(R_1/m\to r_*\). For instance at distances \(H^{-1/2}\) to either side of the pilot root the signs of the population gaps dominate the empirical error and rounding, and strict concavity keeps the upper gap negative further out. Forcing changes cdf values by at most \(1/m\).

Apart from \(O(m^{1-\delta/2})\) exceptional rows, each row has absolute sum at most \(m^{1-\delta/2}\). In such a row at most \(m^{1-\delta/4}\) entries exceed \(m^{-\delta/4}\) in magnitude. In all cells except the first, the pivot and integration coordinates involved in a check have magnitude \(O(\sqrt{\log m})\), because a non-BY candidate has \(p_i>\beta/H\). The lower evidence envelope of every other entry outside those exceptional neighbors is reduced by at most \[
                           O(m^{-\delta/4}\sqrt{\log m}).
\] The same conclusion, with a possibly different exponent and no exceptional entries outside the forced pivot, follows from a common vanishing bound. In the latter case (4.4) holds after reducing \(\delta\) if necessary. Both types of lower ranks may therefore be estimated by reducing the observed scores by this amount and dropping \(O(m^{1-\delta/4})\) observations, with a smaller fixed exponent as needed. The marginal evidence densities are bounded. The empirical cdf bound already obtained controls the additional error, uniformly over the thresholds. Thus \(M\ge m(r_0-o_P(\eta))\) in those cells for every nonexceptional candidate.

For the lower BY rank take \(k_m=\lfloor m\exp(-C_0(\log H)^2)\rfloor\) with \(\theta\sqrt{2C_0}>2\). At \(t=q k_m/(mH)\) the signal density is at least a constant times \(\exp(\theta Q^{-1}(t/b))=H^{\theta\sqrt{2C_0}+o(1)}\). Since \(G(t)/t\) is at least its density at $t$, \(F_m(t)\gg k_m/m\). Here \(k_m/m=m^{-o(1)}\), which dominates every polynomially small error just bounded. Hence \(L\ge k_m\) in the same cells with probability tending to one. The full baseline charge outside the first cell is bounded by \[
               \frac{1+H_m-H_{k_m}}H
                 =O\big((1+\log^2 H)/H\big)=o(\eta).
\] The first cell costs at most \(1/(10H)\).

Take \(\gamma'=1-c_\gamma\eta/2\). Every nonexceptional label with \(p_i\le q\gamma' r_0\) is in BY or has \(u_i\le D_i\) and passes the cost check with probability tending to one, simultaneously. The latter follows from the upper bound \(\gamma' r_0/(r_0-o_P(\eta))+o_P(\eta)<1\) with high probability. The bound \(u_i\le D_i\) also implies membership in \(A_1\) since the forced rank passes at multiplier 1 after putting $i$ back. All these offers have required ranks at most \(m(r_0+o_P(\eta))\), since \(B\le R_\gamma\). Their number divided by m is at least \(F_m(q\gamma'r_0)-o_P(\eta)\ge r_0+c_2\eta\) for some \(c_2>0\), with high probability. Here the positive derivative near the root bounds the increment below, and discarding the exceptional rows costs \(o(\eta)\). The final rank step therefore retains them. In the row-wise version all rows meet the same bounds, so the same argument applies to the full prefix.

The output lies inside BH, which makes \((r_*+o_P(1))m\) discoveries. The preceding lower bound implies a difference of \(o_P(m)\) discoveries. The signal fraction is bounded below and all proportions are bounded, proving equality of limiting powers, namely \(G(qr_*)>0\). BY power is at most \(G(q/H)\to0\). This proves the claim.

\clearpage
\section{The comparison procedures}\label{sec:competitors}
All algorithms use the same nominal $q$. This appendix fixes the variants
and gives enough detail to reconstruct the calculations. These are our
implementations from the cited equations. They do not purport to reproduce
an author's software, numerical tolerances or every optional refinement.

\subsection{Fithian--Lei dBY and dBH}
Let $\mathcal B_\ell(t)$ denote ordinary BH at level $\ell$ on the line
$Z_i(t)=t$, $Z_j(t)=Z_j+\Sigma_{ji}(t-Z_i)$ for $j\ne i$.
Thus $\mathcal B_\ell(Z_i)$ uses the original data. Write $r_i$ for
the observed rank of $p_i$ and put
\[
 \ell_i=\min_{k\ge r_i}\frac{m p_{(k)}}{k},
 \qquad d_i(t)=|\mathcal B_{\gamma q}(t)\cup\{i\}|.
\]
Equivalently $\ell_i$ is the smallest level at which BH includes $i$.
For ties any tied position gives the same minimum. We use
$\gamma=1/H$ for dBY. For dBH it is $1$ in right-sided problems with
nonnegative correlations and $0.9$ otherwise. We use the one-round
rule and cap in \cite[Sections 2--4 and Appendix C]{FL}.
The preliminary set $R^+$ consists of labels with $\ell_i\le2q$ and
\[
         \int_{\mathbb R}
         \frac{\indi\{i\in\mathcal B_{\ell_i}(t)\}}{d_i(t)}\phi(t)\dd t
             \le\beta . \tag{D.1}
\]
The numerator is nondecreasing in the trial level, which makes testing
at $\ell_i$ sufficient. The denominator uses the ordinary pilot union
with $i$. Setting $p_i$ to zero before computing the pilot can raise the
rank further, so the two calculations must be distinguished.
For dBY the pilot itself always passes, by the reciprocal BY bound.
For the nonnegative right-sided pilot at $\gamma=1$ use the monotone
argument in Section~\ref{sec:bins}. The cap $2q$ is below $1/2$ in
every experiment, so nonzero right-sided integrands in (D.1) use $t>0$,
where the boundary null maximizes the normal density.

If $|R^+|\ge d_i(Z_i)$ for each $i\in R^+$, return $R^+$. Otherwise
generate independent $U_i\sim{\rm Unif}(0,1)$, independent of the data.
For the largest $r$ with at least $r$ labels in $R^+$ satisfying
$U_i d_i(Z_i)\le r$, keep exactly those labels. Use the empty set if
there is no such $r$. This is the randomized pruning step of~\cite{FL}.

\subsection{Base and boosted e-BH}
At scale $a>0$ take the marginal likelihood ratio
\[
 e(t)=e^{-a^2/2}\begin{cases}
              \exp(at),&\text{right-sided},\\
              \cosh(at),&\text{two-sided}.
             \end{cases}
\]
The second choice mixes the two signal directions equally. Both have
mean one under a standard normal. The main scale $a=3$ is fixed across
designs. Ordinary e-BH~\cite{WR} keeps the largest $r$ e-values with
$e_{[r]}\ge1/(\beta r)$ at the largest passing rank, with the usual
empty-set convention. Denote its output on the same line by $E(t)$
and write $d_i(t)=|E(t)\cup\{i\}|$ in this subsection.

We use one round of Lee--Ren e-BH-CC~\cite[Eq.~(6) and Section 4]{LR},
with the same level for boosting and final testing. For an observed
nonmember $i$, the test for a positive boosted e-value becomes
\[
 \int_{\mathbb R}\frac{\indi\{e(t)d_i(t)\ge e(Z_i)d_i(Z_i)\}}
                             {d_i(t)}\phi(t)\dd t\le\beta . \tag{D.2}
\]
\par\noindent Indeed the trial multiplier is $1/(\beta e(Z_i)d_i(Z_i))$ and the
conditional expectation of the original e-value is one at the boundary null.

We integrate deterministically along the conditional line. The two-sided mixture is our choice for the inputs
to their general algorithm. The one-sided benchmarks have null means
exactly zero. No extension of the benchmark implementation of (D.2) to
composite nulls is used.

Base members pass because their observed product is at least $1/\beta$,
so the integrand before multiplying by $\phi$ is bounded by $\beta e(t)$.
The positive boosted values are $1/(\beta d_i(Z_i))$. If the base has
size $r$, each additional passing label needs rank $r+1$, and each
original member needs only $r$. Hence the final e-BH returns all
passing labels. The same argument covers $r=0$.

\subsection{Numerical integration of (D.1) and (D.2)}
We integrate over the real line for a right test and on both rays
$t=\pm x$, $x\ge0$, for a two-sided test. On a cell $[l,h]$ take the
smallest and largest possible evidence for each other score as in
Section~\ref{sec:bins}. Evaluate the pilot at the lower and upper vectors,
including the pivot with evidence $l$ and $h$, and take its union
with the pivot. This gives bounds $d_-\le d_i(t)\le d_+$ because
the underlying step-up rejection sets are monotone in evidence.

For (D.1), force the pivot into the numerator calculation at level
$\ell_i$ and bound the forced rank by $k_-,k_+$. For (D.2), put
$T_i=e(Z_i)d_i(Z_i)$. The two lower and upper evidence cutoffs, written
as upper-tail masses, are
\[
  u_\pm=\ell_i k_\pm/(bm)\quad\text{in (D.1)},\qquad
  u_\pm=Q\big(e^{-1}(T_i/d_\pm)\big)\quad\text{in (D.2)} .
\]
Use the inverse on the increasing branch with cutoff zero below the
minimum folded value. With
$M(u)=(\min\{Q(l),u\}-Q(h))_+$, the cell integral lies between
$M(u_-)/d_+$ and $M(u_+)/d_-$. Split the cell with largest remaining
uncertainty until the sum is on one side of the budget. We can discard
regions of zero numerator using $k_+,d_+\le m$ and stop early with
any sufficient lower bound. For example, in (D.2) the event $e(t)\ge T_i$
costs at least its probability divided by $m$.

The code retains the infinite end cells. It finds ranks by iterating
the nondecreasing count map down from $m$ to a fixed point. In grouped
designs it counts the nonpivot scores by binary search within groups,
excluding the pivot exactly. A cutoff determined by an observed order
statistic uses that evidence directly, comparing signed displacements
to the observed gap. This preserves equality when another coordinate is
constant along the line. All simulations use floating point, including
the normal quantiles. A failure to decide within the cell limit stops the
run. The mathematical bounds above do not formally enclose roundoff.
For the singular design we use the same conditional formulas, since the
residual vector is still independent of a unit-variance pivot. This is a
direct extension of the Gaussian implementation to that design.

\clearpage
\subsection{Anchored BY}
We use the largest certified prefix of Ramdas~\cite[Corollary 6.1,
Appendices A and B]{Ramdas}. Write $B=|A_{1/H}|$ and work in increasing
p-value order. Put $y=Q^{-1}(p/2)$ and
\[
 h_t(y)=\frac{(y-t)_+}{2\{\phi(t)-tQ(t)\}},\qquad
 f_n(p)=\sum_{j=1}^5 w_{nj}h_{t_j}(y),\qquad
 (t_j)=(1.5,2,2.5,3,3.25).
\]
The denominator is the expected numerator for a standard folded normal.
Use the frozen weights from Table 7 of~\cite{Ramdas}.
\begin{center}
\small
\begin{tabular*}{.8\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
$n/m$ &1.5&2&2.5&3&3.25\\ \midrule
$(0,0.1]$    & .50&0&.50&0&0\\
$(0.1,0.3]$  & .15&.70&0&0&.15\\
$(0.3,0.6]$  & .15&0&.60&0&.25\\
$(0.6,1]$    & 0&.05&.45&.10&.40\\
\bottomrule
\end{tabular*}
\end{center}
If $B=0$ return the empty set, since the intersection of all hypotheses
permits no addition. Otherwise take the largest prefix length $r\ge B$
for which at every size $1\le n<m$ the $n$ smallest of these $m$ numbers
have nonnegative sum,
\[
   q(1/n-1/m)\,\xi_n f_n(p_{(i)})
     +\frac{\indi\{i\le B\}}{B}-\frac{\indi\{i\le r\}}r,\qquad i=1,\ldots,m.
\]
This checks all subsets of that size. The case $n=m$ holds with equality.
For $\xi_n=1$ the local average score has expectation at most one for
arbitrarily dependent superuniform nulls. Applying the inequality to the
true nulls and taking expectations gives $\fdr\le m_0\beta+q(1-m_0/m)=q$.
This version preserves the BY discovery event exactly, including for
right tests. It can raise power by enlarging a nonempty set.

The code first tests the complement of the BY set as a necessary
constraint, then merges the ordered segments of the score list.
For $n\le m-B$ the minimizing set contains no baseline labels. The
choice between additions and omissions minimizes a discrete convex
cost since both segments are ordered. For $n>m-B$ take every nonbaseline
label and the weakest $n-(m-B)$ baseline labels. Comparisons use a
$10^{-15}$ numerical tolerance.

For the supplementary Gaussian version on D01--D09, use
$C_n=1/[q(1-n/m)]$ and the independent-cap calculation
of~\cite[Section 4 and Appendix B.1]{Ramdas}. For the mean $\bar f_n$
of $n$ independent null scores, approximate
$\E\min(\xi_n\bar f_n,C_n)$ by rounding scores up to a mesh of $0.005$,
convolving by fast Fourier transform and charging the full cap to omitted
mass above the truncated sum. We truncate at the smaller of 8,000 and
the required cap in sum units, rounding the boundary up. Solve for an
expectation below $1-10^{-6}$ if possible with $\xi_n>1$, take running
minima within profiles and allow the analytically valid value one.
These reconstructed factors are a numerical sensitivity check.
The common benchmark always uses $\xi_n=1$.

\bhead{Numerical cross-checks.}
Small problems were recomputed by enumerating Gaussian breakpoints
instead of using adaptive cells. The tests compare 375 conditional
decisions, including 882 active integrals. At a refinement tolerance of
$10^{-7}\beta$ the maximum midpoint discrepancy was below
$5.0\times10^{-8}\beta$. Direct enumeration of intersections agrees with
the anchor implementation on 300 small cases. The archive also checks
ties, pruning, singular designs, grouped counts and the negative controls.
The standard rank implementations require a price at most $1-10^{-11}$
for an extra offer and pad score bounds to reduce rounding errors.

\clearpage
\section{Full benchmark and numerical checks}\label{sec:full}
\subsection{Power and FDR in every panel design}

\begin{table}[!ht]
\centering\footnotesize\setlength{\tabcolsep}{1.8pt}
\caption{Power / FDR in percent, at $q=5\%$.}\label{tab:all}
\vspace{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Method & D01 & D02 & D03 & D04 & D05 & D06 \\
\midrule
BH & 49.74\,/\,{\color{grey}5.11} & 49.51\,/\,{\color{grey}2.17} & 50.33\,/\,{\color{grey}4.52} & 50.60\,/\,{\color{grey}4.00} & 66.62\,/\,{\color{grey}3.40} & 68.94\,/\,{\color{grey}1.52} \\
BY & 33.53\,/\,{\color{grey}0.91} & 33.48\,/\,{\color{grey}0.43} & 27.66\,/\,{\color{grey}0.81} & 25.68\,/\,{\color{grey}0.80} & 40.86\,/\,{\color{grey}0.66} & 46.04\,/\,{\color{grey}0.29} \\
Anchored BY & 33.53\,/\,{\color{grey}0.91} & 33.48\,/\,{\color{grey}0.43} & 27.66\,/\,{\color{grey}0.81} & 25.68\,/\,{\color{grey}0.80} & 40.86\,/\,{\color{grey}0.66} & 46.59\,/\,{\color{grey}0.49} \\
e-BH & 21.46\,/\,{\color{grey}0.20} & 21.55\,/\,{\color{grey}0.10} & 16.94\,/\,{\color{grey}0.25} & 16.21\,/\,{\color{grey}0.16} & 31.03\,/\,{\color{grey}0.34} & 39.17\,/\,{\color{grey}0.15} \\
Singleton & 47.51\,/\,{\color{grey}2.67} & 49.51\,/\,{\color{grey}0.43} & 27.77\,/\,{\color{grey}0.81} & 25.73\,/\,{\color{grey}0.80} & 40.87\,/\,{\color{grey}0.66} & 46.05\,/\,{\color{grey}0.29} \\
\tlabel{Rank, scores only} & 48.93\,/\,{\color{grey}3.83} & 49.51\,/\,{\color{grey}0.60} & 36.23\,/\,{\color{grey}1.83} & 33.04\,/\,{\color{grey}1.67} & 48.53\,/\,{\color{grey}1.27} & 46.33\,/\,{\color{grey}1.02} \\
\midrule
Fithian--Lei dBY & 48.86\,/\,{\color{grey}4.46} & 49.50\,/\,{\color{grey}0.83} & 42.79\,/\,{\color{grey}2.92} & 42.13\,/\,{\color{grey}2.37} & 58.81\,/\,{\color{grey}2.25} & 58.96\,/\,{\color{grey}0.88} \\
Fithian--Lei dBH & 49.64\,/\,{\color{grey}5.03} & 49.51\,/\,{\color{grey}2.41} & 49.70\,/\,{\color{grey}4.37} & 49.83\,/\,{\color{grey}4.15} & 66.26\,/\,{\color{grey}3.34} & 69.68\,/\,{\color{grey}1.66} \\
Lee--Ren e-BH-CC & 48.95\,/\,{\color{grey}4.28} & 49.33\,/\,{\color{grey}2.04} & 39.23\,/\,{\color{grey}2.35} & 33.90\,/\,{\color{grey}2.15} & 55.02\,/\,{\color{grey}1.84} & 49.24\,/\,{\color{grey}1.58} \\
\tlabel{Rank, known design} & 49.74\,/\,{\color{grey}5.11} & 49.51\,/\,{\color{grey}1.48} & 50.33\,/\,{\color{grey}4.52} & 45.11\,/\,{\color{grey}3.50} & 65.14\,/\,{\color{grey}3.02} & 66.20\,/\,{\color{grey}1.32} \\
\bottomrule
\end{tabular*}

\vspace{13pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Method & D07 & D08 & D09 & D10 & D11 & D12 \\
\midrule
BH & 61.28\,/\,{\color{grey}3.46} & 62.03\,/\,{\color{grey}0.50} & 92.85\,/\,{\color{grey}0.50} & 60.02\,/\,{\color{grey}4.44} & 61.98\,/\,{\color{grey}4.53} & 46.24\,/\,{\color{grey}4.28} \\
BY & 34.03\,/\,{\color{grey}0.70} & 31.05\,/\,{\color{grey}0.09} & 78.75\,/\,{\color{grey}0.09} & 35.73\,/\,{\color{grey}0.90} & 35.70\,/\,{\color{grey}0.95} & 23.87\,/\,{\color{grey}0.76} \\
Anchored BY & 34.03\,/\,{\color{grey}0.70} & 32.32\,/\,{\color{grey}0.10} & 89.98\,/\,{\color{grey}0.39} & 35.73\,/\,{\color{grey}0.90} & 35.70\,/\,{\color{grey}0.95} & 23.87\,/\,{\color{grey}0.76} \\
e-BH & 23.19\,/\,{\color{grey}0.34} & 22.61\,/\,{\color{grey}0.05} & 73.74\,/\,{\color{grey}0.06} & 26.68\,/\,{\color{grey}0.36} & 25.29\,/\,{\color{grey}0.41} & 17.62\,/\,{\color{grey}0.18} \\
Singleton & 34.03\,/\,{\color{grey}0.70} & 31.05\,/\,{\color{grey}0.09} & 78.75\,/\,{\color{grey}0.09} & 35.88\,/\,{\color{grey}0.93} & 35.70\,/\,{\color{grey}0.95} & 23.97\,/\,{\color{grey}1.81} \\
\tlabel{Rank, scores only} & 41.21\,/\,{\color{grey}1.83} & 32.01\,/\,{\color{grey}0.10} & 88.86\,/\,{\color{grey}0.28} & 45.19\,/\,{\color{grey}2.04} & 45.31\,/\,{\color{grey}2.01} & 28.03\,/\,{\color{grey}3.01} \\
\midrule
Fithian--Lei dBY & 52.94\,/\,{\color{grey}2.54} & 51.55\,/\,{\color{grey}0.29} & 91.85\,/\,{\color{grey}0.43} & 53.11\,/\,{\color{grey}3.13} & 53.74\,/\,{\color{grey}3.22} & 38.16\,/\,{\color{grey}3.09} \\
Fithian--Lei dBH & 61.13\,/\,{\color{grey}3.72} & 61.44\,/\,{\color{grey}0.48} & 92.81\,/\,{\color{grey}0.50} & 60.43\,/\,{\color{grey}4.46} & 61.13\,/\,{\color{grey}4.42} & 47.02\,/\,{\color{grey}3.68} \\
Lee--Ren e-BH-CC & 45.14\,/\,{\color{grey}2.30} & 46.93\,/\,{\color{grey}0.23} & 91.45\,/\,{\color{grey}0.41} & 49.63\,/\,{\color{grey}2.64} & 49.73\,/\,{\color{grey}2.68} & 34.29\,/\,{\color{grey}3.03} \\
\tlabel{Rank, known design} & 58.07\,/\,{\color{grey}3.19} & 62.03\,/\,{\color{grey}0.50} & 92.85\,/\,{\color{grey}0.50} & 60.02\,/\,{\color{grey}4.44} & 59.30\,/\,{\color{grey}4.08} & 44.14\,/\,{\color{grey}3.46} \\
\bottomrule
\end{tabular*}
\ffoot{The first number in each cell is average signal power. The second
is mean FDP. Every cell uses 8,000 realizations. The last four rows in each
block use the true design. Unrounded values, MCSEs, probability of any
rejection and mean rejection counts are in \texttt{results/summary.csv}.
Supersets can have smaller or larger FDR than their subsets.}
\end{table}

\bhead{Reading the comparisons.}
BH has the largest possible power among subsets of its discoveries.
The small difference between BH and dBH in the panel hides changes in
both directions. The known-design rank rule exactly matches BH on
D01, D03, D08, D09 and D10 by construction. Its scores-only counterpart
can miss a large fraction of discoveries when their support disappears
in a worst-case shift. In the two one-signal designs the gap from BH is
less than a percentage point. In D08 it exceeds 30 points.

\clearpage
\subsection{Global nulls and sparse signals}

\begin{table}[!ht]
\centering\small
\caption{Global-null FDR in percent, at $q=5\%$.}\label{tab:null}
\begin{tabular*}{.88\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Method & N01, two-sided factor & N02, right AR(1) \\
\midrule
BH & 2.05\,{\scriptsize\color{grey}(0.11)} & 5.14\,{\scriptsize\color{grey}(0.28)} \\
BY & 0.32\,{\scriptsize\color{grey}(0.06)} & 0.99\,{\scriptsize\color{grey}(0.15)} \\
Anchored BY & 0.32\,{\scriptsize\color{grey}(0.06)} & 0.99\,{\scriptsize\color{grey}(0.15)} \\
e-BH & 0.17\,{\scriptsize\color{grey}(0.04)} & 0.28\,{\scriptsize\color{grey}(0.06)} \\
Singleton & 0.32\,{\scriptsize\color{grey}(0.06)} & 4.65\,{\scriptsize\color{grey}(0.27)} \\
\tlabel{Rank, scores only} & 0.53\,{\scriptsize\color{grey}(0.08)} & 5.01\,{\scriptsize\color{grey}(0.28)} \\
\midrule
Fithian--Lei dBY & 0.59\,{\scriptsize\color{grey}(0.08)} & 4.98\,{\scriptsize\color{grey}(0.28)} \\
Fithian--Lei dBH & 2.24\,{\scriptsize\color{grey}(0.11)} & 5.10\,{\scriptsize\color{grey}(0.28)} \\
Lee--Ren e-BH-CC & 1.68\,{\scriptsize\color{grey}(0.11)} & 5.01\,{\scriptsize\color{grey}(0.28)} \\
\tlabel{Rank, known design} & 1.18\,{\scriptsize\color{grey}(0.10)} & 5.04\,{\scriptsize\color{grey}(0.27)} \\
\bottomrule
\end{tabular*}
\ffoot{Each entry uses 10,000 vectors. Under the global null FDR is the
probability of any rejection. Parentheses are batch MCSEs in percentage
points. Estimates just above 5\% in N02 are within one MCSE of 5\%.}
\end{table}

\begin{table}[!ht]
\centering\small\setlength{\tabcolsep}{2pt}
\caption{One signal in 1,000 tests at $q=10^{-4}$.}\label{tab:rare}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Power (\%)}&\multicolumn{2}{c}{FDR divided by $q$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Method & S01 & S02 & S01 & S02\\
\midrule
BH & 51.23\,{\scriptsize\color{grey}(0.63)} & 50.75\,{\scriptsize\color{grey}(0.81)} & 1.037\,{\scriptsize\color{grey}(0.022)} & 0.854\,{\scriptsize\color{grey}(0.013)} \\
BY & 37.38\,{\scriptsize\color{grey}(0.82)} & 36.80\,{\scriptsize\color{grey}(0.95)} & 0.134\,{\scriptsize\color{grey}(0.007)} & 0.123\,{\scriptsize\color{grey}(0.004)} \\
Anchored BY & 37.38\,{\scriptsize\color{grey}(0.82)} & 36.80\,{\scriptsize\color{grey}(0.95)} & 0.134\,{\scriptsize\color{grey}(0.007)} & 0.123\,{\scriptsize\color{grey}(0.004)} \\
e-BH & 4.08\,{\scriptsize\color{grey}(0.33)} & 3.90\,{\scriptsize\color{grey}(0.33)} & $\dagger$ & $\dagger$ \\
Singleton & 51.20\,{\scriptsize\color{grey}(0.63)} & 50.75\,{\scriptsize\color{grey}(0.81)} & 0.528\,{\scriptsize\color{grey}(0.014)} & 0.378\,{\scriptsize\color{grey}(0.011)} \\
\tlabel{Rank, scores only} & 51.23\,{\scriptsize\color{grey}(0.63)} & 50.75\,{\scriptsize\color{grey}(0.81)} & 0.760\,{\scriptsize\color{grey}(0.017)} & 0.594\,{\scriptsize\color{grey}(0.012)} \\
\midrule
Fithian--Lei dBY & 51.20\,{\scriptsize\color{grey}(0.63)} & 49.83\,{\scriptsize\color{grey}(0.83)} & 0.951\,{\scriptsize\color{grey}(0.021)} & 0.678\,{\scriptsize\color{grey}(0.011)} \\
Fithian--Lei dBH & 51.23\,{\scriptsize\color{grey}(0.63)} & 50.90\,{\scriptsize\color{grey}(0.81)} & 1.030\,{\scriptsize\color{grey}(0.022)} & 0.928\,{\scriptsize\color{grey}(0.015)} \\
Lee--Ren e-BH-CC & 51.23\,{\scriptsize\color{grey}(0.63)} & 35.43\,{\scriptsize\color{grey}(0.76)} & 0.778\,{\scriptsize\color{grey}(0.017)} & 0.744\,{\scriptsize\color{grey}(0.014)} \\
\tlabel{Rank, known design} & 51.23\,{\scriptsize\color{grey}(0.63)} & 50.75\,{\scriptsize\color{grey}(0.81)} & 1.037\,{\scriptsize\color{grey}(0.022)} & 0.735\,{\scriptsize\color{grey}(0.012)} \\
\bottomrule
\end{tabular*}
\ffoot{Power uses 4,000 ordinary draws per design. The FDR ratios use
20,000 separate importance draws per design. Parentheses give one MCSE
in the units of the column. $\dagger$ The importance run produced zero
and one positive e-BH FDPs, respectively. The conditional estimates of
FDR divided by $q$ from (5.1) are $(1.331\pm0.003)\times10^{-5}$ and
$(2.332\pm0.005)\times10^{-5}$, with one MCSE. All original estimates
remain available in the archive.}
\end{table}

In S01 the exact BH and BY ratios are $0.999$ and $0.999/H_{1000}$.
For S02, (5.1) gives $0.8360$ (MCSE $0.0009$) for BH and $0.1195$
(MCSE $0.0001$) for BY. These provide checks on the mixture estimates.
The S01 estimates above one are consistent with simulation variation.
For example the known-design rule equals BH there and its exact ratio
is $0.999$.

\clearpage
\subsection{Calibration choices and running time}

\begin{table}[!ht]
\centering\small\setlength{\tabcolsep}{2pt}
\caption{Sensitivity to the anchor multiplier and likelihood scale.}
\label{tab:sens}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{D01--D09, two-sided}&\multicolumn{2}{c}{D10--D12, right}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Method & Power & FDR & Power & FDR\\
\midrule
Anchored BY, fixed & 40.46\,{\scriptsize\color{grey}(0.10)} & 0.588\,{\scriptsize\color{grey}(0.020)} & 31.76\,{\scriptsize\color{grey}(0.17)} & 0.870\,{\scriptsize\color{grey}(0.044)} \\
Anchored BY, calibrated & 40.47\,{\scriptsize\color{grey}(0.10)} & 0.588\,{\scriptsize\color{grey}(0.020)} & --- & --- \\
\midrule
Lee--Ren, $a=1$ & 35.56\,{\scriptsize\color{grey}(0.12)} & 0.959\,{\scriptsize\color{grey}(0.031)} & 32.77\,{\scriptsize\color{grey}(0.13)} & 1.740\,{\scriptsize\color{grey}(0.081)} \\
Lee--Ren, $a=2$ & 38.55\,{\scriptsize\color{grey}(0.11)} & 1.492\,{\scriptsize\color{grey}(0.036)} & 36.27\,{\scriptsize\color{grey}(0.17)} & 2.030\,{\scriptsize\color{grey}(0.083)} \\
Lee--Ren, $a=3$ & 51.02\,{\scriptsize\color{grey}(0.11)} & 1.909\,{\scriptsize\color{grey}(0.037)} & 44.55\,{\scriptsize\color{grey}(0.20)} & 2.783\,{\scriptsize\color{grey}(0.082)} \\
\midrule
\tlabel{Rank, scores only} & 47.18\,{\scriptsize\color{grey}(0.11)} & 1.382\,{\scriptsize\color{grey}(0.031)} & 39.51\,{\scriptsize\color{grey}(0.18)} & 2.350\,{\scriptsize\color{grey}(0.082)} \\
\tlabel{Rank, known design} & 59.89\,{\scriptsize\color{grey}(0.11)} & 2.571\,{\scriptsize\color{grey}(0.041)} & 54.49\,{\scriptsize\color{grey}(0.20)} & 3.995\,{\scriptsize\color{grey}(0.081)} \\
\bottomrule
\end{tabular*}
\ffoot{All entries are percentages with MCSEs in parentheses.
The calibrated anchor uses the numerical reconstruction for folded
Gaussian tests only. Its average gain over the fixed version was
$0.0067$ percentage points (paired MCSE $0.0004$) on D01--D09.
The likelihood scales are compared on the same realizations. No scale
was selected by taking the best result for a design.}
\end{table}

\begin{table}[!ht]
\centering\small\setlength{\tabcolsep}{3pt}
\caption{Time per vector, in milliseconds, on an Intel N100.}
\label{tab:timing}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
&\multicolumn{3}{c}{Median}&\multicolumn{2}{c}{F20 quartiles}\\
\cmidrule(lr){2-4}\cmidrule(l){5-6}
Method & D05 & D09 & F20 & 25th & 75th\\
\midrule
BH & 0.032 & 0.031 & 2.106 & 1.995 & 2.214 \\
BY & 0.042 & 0.041 & 2.205 & 2.090 & 2.338 \\
Anchored BY & 0.184 & 0.175 & 3.956 & 3.703 & 4.257 \\
e-BH & 0.045 & 0.044 & 2.637 & 2.511 & 2.779 \\
Singleton & 0.052 & 0.049 & 2.353 & 2.233 & 2.467 \\
\tlabel{Rank, scores only} & 0.825 & 0.873 & 7.582 & 7.217 & 8.022 \\
\midrule
Fithian--Lei dBY & 0.523 & 0.421 & 20.135 & 11.493 & 32.260 \\
Fithian--Lei dBH & 0.586 & 0.634 & 24.586 & 16.797 & 34.572 \\
Lee--Ren e-BH-CC & 0.416 & 0.244 & 37.084 & 11.986 & 43.121 \\
\tlabel{Rank, known design} & 6.044 & 0.315 & 11.686 & 10.926 & 12.471 \\
\bottomrule
\end{tabular*}
\ffoot{A separate run used 201 shared vectors per design, one warm-up and
random order of vectors and methods. Timings exclude generation, compilation
and construction of the reusable conditional comparator object. They
include sorting, per-call input checks and the final selection. BLAS uses
one thread. The implementation uses NumPy and SciPy, plus C++17 kernels
for the anchor and conditional comparators. The rank methods use
vectorized Python with compiled numerical library functions.}
\end{table}

The dense-matrix calculation in D05 is slower than either conditional
competitor in this implementation. D09 uses the independence shortcut.
In F20 the grouped rank calculation shares bounds across candidates in
one group and cell. The median times reflect both these differences in
work and differences in implementation.

\clearpage
\section{What limits the power of rank calibration?}\label{sec:refine}
\subsection{Which changes can only add rejections?}
Write $A^\circ_\gamma$ for the rule of Section~\ref{sec:rule} using the
true conditional cost $C(u_i)$ in place of the cell bound, with no
analytic shortcut. In this appendix $A^\circ_\gamma$ denotes the calibrated
set, distinct from the ordinary pilot set $A_\gamma$.

\bhead{Proposition 3 (refinement and the full BH pilot).}
Fix the pilot, output convention, tail and level, with shortcuts disabled.
Refining a grid by subdivision cannot remove a discovery. Neither can
reducing a valid absolute bound or replacing the bounded construction
by the true signed row on that grid. Every such output is contained in
$A^\circ_\gamma$. In contrast, if $\gamma=1$ the output can only be
$A_1$ or $A_{1/H}$ for \emph{any} valid cost check in the rule.

\bhead{Proof.}
On subcells the maximum possible change in evidence can only decrease.
For bounded correlations this holds simultaneously for a subcell
containing the observed pivot and one used for integration. With the
known row, every coordinate interval is contained in the corresponding
bounded interval. Forcing the pivot can only add a hit to the lower
counts and supplies at most one hit in the upper counts. Thus the
lower rank bounds $L,M$ cannot decrease and the upper bound $U$ cannot
increase. The upper weight cannot increase either. Integrate the
pointwise comparison. All existing offers remain at their previous
required ranks, while new offers can only increase the final feasible
size, also for the prefix version. True costs are below all upper
bounds. Finally with $\gamma=1$ every extra candidate needs rank
$R_1$, since forcing an existing BH member preserves the rank. If any
such offer is missing, only BY can survive. Otherwise all BH labels
pass together.\finish

\bhead{Computing the ideal decision.}
For $w=1$, on a cell $[a,d]$ let $P$ also upper bound $D(v)$, computed
just like the upper BY bound using the pilot cutoff. The following
simple lower and upper functions bound the exact cost integrand,
\[
 \max\left\{\frac{\indi\{Hv\le L\}}U,\frac{\indi\{v\le u_i\}}P\right\}
 \quad\text{and}\quad
 \max\left\{\frac{\indi\{Hv\le U\}}L,\frac{\indi\{v\le u_i\}}M\right\}.
\]
These are step functions with elementary integrals. Start at
$[0,\max(u_i,m/H)]$, which covers the support. Bisect the cell with
largest integrated gap until the total upper or lower bound decides
the comparison with one.

With the known row this terminates almost surely in exact arithmetic.
There are finitely many changes in any hit indicator, since a constant,
affine or absolute affine score in $x(v)$ is compared to fixed thresholds.
An identically tied coordinate is counted throughout. A cell missing
these change points has zero gap. Thus at most twice the number of
change points plus two cells have positive gap at any stage. For every
$\varepsilon>0$ only finitely many nodes in the bisection tree can have
gap above $\varepsilon$, since a gap is at most cell length. The largest
gap, hence the total gap, tends to zero if splitting continues.
On each open interval where BY does not select $i$, $C(u)$ increases
strictly with $u$, at slope $1/D(u)$ away from changes. The conditional
coordinate is continuous, even under nonnull means and even for a
singular covariance. Thus an eligible non-BY candidate hits equality
with probability zero. The implementation compares the price to $1-10^{-11}$ and aborts if
200,000 cell evaluations do not resolve a decision.

\clearpage
\subsection{Where discoveries are lost}
We investigated the differences in Table~\ref{tab:paired} after the main
run. We selected five dependent designs and generated fresh paired data,
20 batches of 100 vectors per design. This is an exploratory diagnostic
with no change to the primary method settings. The price refinement uses
the signed row and the preceding interval calculation. It is a way to
separate a conservative numerical bound from the rule that bound
implements.

\begin{table}[!ht]
\centering\small\setlength{\tabcolsep}{2.6pt}
\caption{Fixed pilot choices and successive losses on fresh data.}
\label{tab:refine}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
& D04 & D05 & D06 & D07 & D12\\
\midrule
\multicolumn{6}{@{}l}{\itshape\color{grey}Power} \\
BH & 51.03 & 65.71 & 68.45 & 61.45 & 44.54 \\
BY & 25.48 & 40.16 & 44.61 & 34.34 & 23.27 \\
Fithian--Lei dBH & 50.04 & 65.39 & 69.28 & 61.34 & 45.31 \\
Rank, scores only & 33.20 & 47.59 & 44.88 & 41.87 & 27.46 \\
Scores only, $\gamma_d$ & 30.77 & 41.94 & 44.80 & 37.85 & 25.16 \\
Rank, known design & 45.55 & 64.25 & 65.56 & 58.18 & 42.31 \\
\tlabel{Refined}, $\gamma_d$ & 47.44 & 64.34 & 66.68 & 59.21 & 42.60 \\
Refined, $\gamma=0.9$ & 46.82 & 64.25 & 67.55 & 58.08 & 43.05 \\
Refined, $\gamma=1$ & 44.94 & 58.85 & 68.45 & 54.51 & 43.14 \\
\midrule
\multicolumn{6}{@{}l}{\itshape\color{grey}Effect of refinement at the same pilot and losses relative to BH} \\
Gain from refinement & 1.89\,{\scriptsize\color{grey}(0.19)} & 0.09\,{\scriptsize\color{grey}(0.01)} & 1.12\,{\scriptsize\color{grey}(0.18)} & 1.03\,{\scriptsize\color{grey}(0.16)} & 0.29\,{\scriptsize\color{grey}(0.06)} \\
Eligibility loss & 1.55\,{\scriptsize\color{grey}(0.18)} & 0.82\,{\scriptsize\color{grey}(0.05)} & 1.70\,{\scriptsize\color{grey}(0.12)} & 0.80\,{\scriptsize\color{grey}(0.08)} & 1.24\,{\scriptsize\color{grey}(0.09)} \\
Cost check loss & 1.30\,{\scriptsize\color{grey}(0.07)} & 0.52\,{\scriptsize\color{grey}(0.03)} & 0.00\,{\scriptsize\color{grey}(0.00)} & 1.20\,{\scriptsize\color{grey}(0.05)} & 0.03\,{\scriptsize\color{grey}(0.01)} \\
Final rank loss & 0.75\,{\scriptsize\color{grey}(0.15)} & 0.02\,{\scriptsize\color{grey}(0.01)} & 0.07\,{\scriptsize\color{grey}(0.02)} & 0.24\,{\scriptsize\color{grey}(0.07)} & 0.68\,{\scriptsize\color{grey}(0.11)} \\
\bottomrule
\end{tabular*}
\ffoot{Powers are percentages. Differences are in percentage points with
paired MCSEs. All refinements use the known matrix. The standard
known-design pilot is $\gamma_d=1-0.30H^{-1/4}$ at this dimension.
The row using $\gamma_d$ with scores only still has no correlation input.
The bottom three losses sum to the BH power minus refined power at
$\gamma_d$, apart from rounding. Intermediate sets are solely for
accounting. They need not control FDR.}
\end{table}

In D04, improving the integral at the same pilot gained $1.89$ points
(MCSE $0.19$), leaving a $2.60$ point gap to dBH (MCSE $0.26$).
Relative to BH, eligibility $u_i\le D_i$ cost $1.55$ points. The cost
test removed another $1.295$ points and the final rank requirement
removed $0.745$. Here all three restrictions matter. In D06 the price
test at the same pilot removed no further signals in this sample.

Increasing the pilot to one produced the observed BH power in D06.
In D05 it lost $5.50$ points relative to the refined default. The
all-or-nothing decision in Proposition 3 explains why a more aggressive
pilot need not yield more power. Selecting whichever pilot gives the
most rejections after seeing the data would require a new validity
argument.


\begin{thebibliography}{12}
\bibitem{Dobriban} E.~Dobriban. The Benjamini--Hochberg procedure can fail to control the FDR for correlated two-sided Gaussian tests. \arx{2607.12208v1}.
\end{thebibliography}
\end{document}